\documentclass[10pt,twocolumn,letterpaper]{article}
\usepackage[top=0.95in,bottom=1.0in,left=0.82in,right=0.82in,columnsep=0.3in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amsthm}
\usepackage{newtxtext,newtxmath}
\usepackage{microtype}
\usepackage{booktabs,array,tabularx}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{titlesec}
\usepackage{caption}
\usepackage[hyphens]{url}
\definecolor{linkc}{rgb}{0.0,0.36,0.52}
\usepackage[colorlinks=true,linkcolor=linkc,citecolor=linkc,urlcolor=linkc,
  pdftitle={Threshold Release Without a Ceremony: committed ML-KEM key schedules and their secrecy when corruption follows the ciphertext},
  pdfauthor={Ember Arlynx},
  pdfsubject={Release 1 (2026-12-23), revised 2026-12-26}]{hyperref}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning,decorations.pathreplacing}
\tikzset{
  >={Stealth[length=1.7mm,width=1.3mm]},
  every picture/.style={line width=0.5pt,font=\footnotesize},
  lbl/.style={font=\scriptsize,inner sep=1pt},
  bx/.style={draw,align=center,inner sep=2.5pt,font=\scriptsize},
  grey/.style={fill=black!18},
  faint/.style={draw=black!45,text=black!55},
}

\titleformat{\section}{\Large\bfseries}{\thesection}{0.8em}{}
\titleformat{\subsection}{\large\bfseries}{\thesubsection}{0.7em}{}
\titlespacing*{\section}{0pt}{2.2ex plus .6ex minus .2ex}{1.1ex}
\titlespacing*{\subsection}{0pt}{1.7ex plus .5ex minus .2ex}{0.8ex}
\setlist{nosep,leftmargin=1.6em}
\newtheoremstyle{result}{0.9ex}{0.6ex}{}{}{\bfseries}{.}{0.5em}{}
\theoremstyle{result}
\newtheorem{res}{Result}
\newtheorem{stm}{Statement}

\newcommand{\GF}{\mathrm{GF}}
\newcommand{\Adv}{\mathrm{Adv}}
\newcommand{\isa}[1]{\texttt{\small #1}}
\newcommand{\lean}[1]{{\small\ttfamily\begingroup\def\_{\char`\_\allowbreak}#1\endgroup}}
\newcommand{\kB}{\,kB}
\newcommand{\MB}{\,MB}
\newcommand{\para}[1]{\smallskip\noindent\textbf{#1}\quad}
\newcommand{\RR}{\raggedright\arraybackslash}
\newcommand{\cat}{\,\|\,}
\newcommand{\rpart}[1]{\par\smallskip\noindent\emph{#1}\ }
\newcommand{\src}[2]{\par\nopagebreak{\raggedleft\footnotesize\renewcommand{\isa}[1]{\texttt{##1}}\emph{#1:} #2\par}}

\begin{document}

\twocolumn[{%
\begin{center}
{\LARGE\bfseries Threshold Release Without a Ceremony\par}
\vspace{0.6ex}
{\large Committed ML-KEM key schedules, and their secrecy when corruption follows the ciphertext\par}
\vspace{1.6ex}
{\large Ember Arlynx\par}
\vspace{0.3ex}
{\small \texttt{ember@ember.software} \quad$\cdot$\quad ORCID 0009-0002-3750-9516\par}
\vspace{0.2ex}
{\small 23 December 2026, revised 26 December 2026 \quad$\cdot$\quad \emph{IACR AI Policy: Predominantly AI-generated work}\par}
\vspace{0.2ex}
{\small \href{https://doi.org/10.5281/zenodo.25568605}{\texttt{doi:10.5281/zenodo.25568605}} \quad$\cdot$\quad \href{https://doi.org/10.5281/zenodo.25568604}{\texttt{doi:10.5281/zenodo.25568604}} (all versions)\par}
\end{center}
\vspace{0.6ex}
{\small\noindent\textbf{Abstract.}\quad
Threshold encryption to a committee normally begins with an interactive distributed key generation that fixes the
committee and its access structure. We study threshold release with no joint setup. Each member independently derives
ML-KEM-768 key pairs for future events from a 32-byte master secret and publishes one 56-byte Merkle commitment; a
sender shares a message key along any monotone threshold formula over members and events, and each member releases an
event by publishing a verifiable 64-byte seed and puncturing its tree. We prove in Isabelle/CryptHOL that two
decryptors of one policy obtain the same result on every ciphertext, also one from a malicious sender, unless a key
regenerated from a released seed fails to decapsulate an encapsulation made to it. For a KEM of the form of ML-KEM
we bound the search for such a failure in the random-oracle model, also machine-checked, and estimate the bound
for ML-KEM-768 at $2^{-51}$ after $2^{64}$ hash queries by a sender who also generates the keys (FIPS~203 gives
$2^{-164.8}$ per encapsulation for an honestly generated key). In the same development we prove selective-opening
confidentiality under adaptive corruption after the challenge ciphertext, in the classical random-oracle model, for a
policy fixed in advance or chosen from a fixed family; an extension to the quantum random-oracle model, by adaptive
reprogramming and semi-classical one-way-to-hiding down to K-PKE IND-CPA, is proved on paper. With per-ticket keys,
omitted transactions remain confidential. For Ethereum's encrypted-mempool architecture we prove on paper that
Reed--Solomon code-indexed schedules close same-slot proposer twin-block equivocation under unmodified FIPS~203
ML-KEM and collision resistance, and that possession-voted private delivery forces $t + f \le t_h \le n - f$ and so
caps option-free reconstruction thresholds at $t \le n - 2f$. We therefore pair committed schedules with a compact
common-matrix Module-LWE tier (Construction~S) whose reconstruction threshold is $t = n - f$, with no time-lock and
no stake. Its privacy thresholds are lower. At $n = 128$ and $f = 42$, where $t = 86$ (one more than $2f + 1$), a
2.61\kB{} ciphertext hides the key from any 70 shares under a static release schedule, and a 3.54\kB{} ciphertext
from any 78 shares under adaptive corruption after the ciphertext in the random-oracle model; a twin-block proposer
holds at most $f + 28 = 70$. Construction~S's static and adaptive-ROM secrecy reductions and zero-slack Ligero
soundness are proved on paper, its range-polynomial characterizations, challenge-agreement bound, reconciliation
invariance and adaptive hybrid bijection are machine-checked in Lean~4, and the primal Core-SVP cost against a
sibling block's key after one release is estimated at 125.3, 119.1 and 113.6 bits across the rank-5 moduli for
$n \le 128$, $512$ and $2{,}048$ (159.1, 151.8 and 145.1 bits at rank~6). A spoiled slot is settled by one prepaid
keyset or, for large committees, by a succinct re-encryption proof (532--589\kB{} against an 877\kB{} keyset at
$n = 2{,}048$).\par}
\vspace{2.5ex}
}]

\section{Introduction}\label{sec:problem}

Alice wants a bid to become decryptable once two committees have each attested that an auction has closed: two
of three guardians she trusts, and three of the four validators of a chain. The guardians and the validators
have never exchanged a message, and none of them knows that Alice exists. Each of the seven published one
commitment some weeks ago. Alice fetches seven public keys, checks each against its member's commitment, and
encrypts the bid. When the auction closes, each party publishes a 64-byte seed with a short Merkle path. Anyone
who holds two guardian seeds and three validator seeds can decrypt the bid. Nobody ran a key-generation
protocol, and no member ever saw Alice's ciphertext.

We require five properties of such a scheme.
\begin{itemize}
\item \emph{Silent setup.} A member computes what it publishes alone. It receives no message from another member
  and none from a sender: there is no distributed key generation and no other setup ceremony.
\item \emph{Sender-chosen policy.} A policy is any formula of threshold gates over pairs of a member and an
  event, and may span committees that do not know of each other.
\item \emph{Short, publicly verifiable release.} One message of fixed size per member and event serves every
  ciphertext encrypted to that event, and anyone can verify it.
\item \emph{Accountability.} A release that does not yield the committed key is evidence against its
  member.
\item \emph{Secrecy.} Members and releases that do not satisfy the policy reveal nothing, also when the
  adversary chooses whom to corrupt after it has seen the ciphertext. A message encrypted to an event that did
  not occur remains confidential, also against a party that later obtains every member's state.
\end{itemize}

Members that never interact share no key. Each must therefore hold keys of its own, and the sender must split its
secret among them: one public-key ciphertext per member, each containing a share. This is
\emph{share-and-encrypt}, which Reyzin, Smith and Yakoubov define and prove secure under static
corruption~\cite{reyzin2018turning}. Release by publishing a secret is older. In 1996 Rivest, Shamir and Wagner
described agents that do not coordinate and that each publish one secret per time period, with the user choosing
the agents and a threshold~\cite{rivest1996timelock}. Neither is new here.

This paper works out silent threshold release for consensus outcomes from unmodified FIPS~203 ML-KEM~\cite{nist2024fips203}
and pairs it with a compact Module-LWE mempool tier. Sections~\ref{sec:scheme} and~\ref{sec:why} derive what each
member must commit to in advance for the five requirements to hold, and show why naive shared randomness fails under
rogue or revealed keys. Section~\ref{sec:late} proves receiver selective-opening secrecy under adaptive corruption
after the ciphertext is published, machine-checked in the classical random-oracle model and on paper in the quantum
one. Section~\ref{sec:tickets}
introduces per-ticket tree covers so transactions omitted from a decided block stay confidential.
Section~\ref{sec:mempool} applies the framework to Ethereum's encrypted mempool: we prove that Reed--Solomon
code-indexed schedules close same-slot proposer twin-block equivocation under stock ML-KEM, prove that interactive
possession-voted private delivery is bounded by $t \le n - 2f$ once endogenous reveal optionality is excluded, and
present Construction~S, a common-matrix Module-LWE tier with zero-slack registration proofs and 2.61--3.54\kB{} public
ciphertexts at $n = 128$ and reconstruction threshold $t = n - f$ (hiding the key from $70$ or $78$ of $86$ shares at
$n = 128$, where $f = 42$ and $2f + 1 = 85$), whose spoiled slots are settled by one prepaid
keyset or, for large committees, by a succinct re-encryption proof. Section~\ref{sec:proved} states every formal result
in one place, separating the machine-checked theorems (Isabelle/CryptHOL for committed schedules, Lean~4 for the
algebra of Construction~S) from paper proofs and from concrete estimates.

\section{The construction}\label{sec:scheme}

\para{Members, events, policies.} A \emph{member} $i$ is a party with an identifier in some registry, such as a
validator set or a list of guardians. A \emph{tag} $T$ identifies an event in 41 bytes: a constant label of
12 bytes, and the kind of evidence that determines whether it occurred (the chain's own consensus, a clock, a light client, signed packets, a
notary), a chain, an epoch, an instance and an outcome. An \emph{instance} is the set of tags that differ only
in the outcome, and at most one of them occurs. Two tags of one instance \emph{conflict}. An \emph{atom} is a
pair $(i, T)$. A sender chooses \emph{committees}, each a list of members with one tag, and a formula of
threshold gates over the positions of the committees. The basic case is one committee of $n$ members and one
gate, $t$ of $n$.

Alice has two committees. The guardians $G_1, G_2, G_3$ have a tag $T$ for ``the auction closed''. The
validators $V_1, \dots, V_4$ have a tag $T'$ in the instance of height 100 of their chain, with the outcome
``batch $A$ closes here''. Her formula is two of the first committee and three of the second.

\para{Primitives.} ML-KEM-768 is used through its key generation from a 64-byte seed and its encapsulation with
given coins, the internal functions of the standard~\cite{nist2024fips203}. $H$ is Keccak-256 and $X$ is
SHAKE256. Every use of a hash has its own label, which we omit. A message body is encrypted with
ChaCha20-Poly1305 under a key that the ciphertext commits to.

\para{Key schedule and commitment.} For an epoch a member holds one 32-byte \emph{master secret}, the root of a
binary tree in which the two children of a node $v$ are the two halves of $X(v)$. A tag has a path of 232 bits:
chain, epoch, kind, instance, outcome. With $v_T$ the node at the path of $T$, the member's \emph{seed} for $T$
is
\[ \sigma = X(v_T \cat i \cat T), \]
64 bytes, used whole as the randomness of ML-KEM key generation, which yields $(ek, dk)$. The family of these
key pairs, one per tag, is the member's \emph{key schedule}. The member's leaf for $T$ is
\[ \ell_T = H\bigl(i \cat T \cat H(\sigma) \cat H(ek)\bigr). \]
The member publishes one \emph{commitment}, 56 bytes: its identifier, the chain, the epoch, the number of its
tags, and the root of the Merkle tree over its leaves in path order. For each tag it serves $ek$ with
$H(\sigma)$ and the Merkle path of the leaf, to anyone who asks. Figure~\ref{fig:schedule} shows the key
schedule of $V_1$.

\begin{figure}[t]
\centering
% Validator V1's key schedule, drawn with two instances of two outcomes. Instance 100 is decided with T1, the tag of Alice's bid.
\begin{tikzpicture}[x=1cm,y=1cm]
\tikzset{
  nd/.style={draw,circle,minimum size=4.6mm,inner sep=0pt,font=\scriptsize},
  gone/.style={nd,densely dashed,draw=black!55,text=black!55},
  kept/.style={nd,line width=1.1pt},
  bb/.style={draw,minimum width=1.5cm,minimum height=4.6mm,inner sep=1pt,font=\scriptsize},
  h/.style={draw,minimum width=6.6mm,minimum height=4.6mm,inner sep=1pt,font=\scriptsize}}
\def\xa{0}\def\xb{1.95}\def\xc{3.9}\def\xd{5.85}
% the tree of pseudorandom values
\node[gone] (s) at (2.925,0) {};
\node[gone] (A) at (0.975,-0.95) {};
\node[kept] (B) at (4.875,-0.95) {};
\node[gone] (v1) at (\xa,-1.9) {$v_1$};
\node[gone] (v2) at (\xb,-1.9) {$v_2$};
\node[nd] (v3) at (\xc,-1.9) {$v_3$};
\node[nd] (v4) at (\xd,-1.9) {$v_4$};
\foreach \a/\b in {s/A,A/v1,A/v2} \draw[densely dashed,black!55] (\a) -- (\b);
\draw[densely dashed,black!55] (s) -- (B);
\draw (B) -- (v3) (B) -- (v4);
\node[lbl,anchor=east] at ([xshift=-1.5pt]A.west) {instance 100};
\node[lbl,anchor=west] at ([xshift=1.5pt]B.east) {instance 101};
\node[lbl,anchor=west] at ([xshift=1.5pt]s.east) {master secret, 32 bytes};
% seeds and keys
\foreach \i/\x/\f in {1/\xa/black!18,2/\xb/white,3/\xc/white,4/\xd/white} {
  \node[bb,fill=\f] (g\i) at (\x,-2.75) {$\sigma_{\i}$};
  \node[bb] (k\i) at (\x,-3.6) {$ek_{\i},\,dk_{\i}$};
  \draw[->] (g\i) -- (k\i);
}
\draw[->,densely dashed,black!55] (v1) -- (g1);
\draw[->,densely dashed,black!55] (v2) -- (g2);
\draw[->] (v3) -- (g3); \draw[->] (v4) -- (g4);
% the Merkle tree
\node[h] (l1) at (\xa,-4.5) {$\ell_1$};
\node[h,grey] (l2) at (\xb,-4.5) {$\ell_2$};
\node[h] (l3) at (\xc,-4.5) {$\ell_3$};
\node[h] (l4) at (\xd,-4.5) {$\ell_4$};
\foreach \i in {1,...,4} \draw[->] (k\i) -- (l\i);
\foreach \i/\x in {1/\xa,2/\xb,3/\xc,4/\xd} \draw[->] (g\i.east) -- ++(0.13,0) |- (l\i.east);
\node[h] (m1) at (0.975,-5.4) {}; \node[h,grey] (m2) at (4.875,-5.4) {};
\node[h] (r) at (2.925,-6.2) {root};
\draw (l1) -- (m1) (l2) -- (m1) (l3) -- (m2) (l4) -- (m2) (m1) -- (r) (m2) -- (r);
\node[lbl,anchor=west] at (3.35,-6.25) {in the public commitment};
% braces
\draw[decorate,decoration={brace,amplitude=3pt}] (-0.92,-2.1) -- (-0.92,0.2) node[lbl,midway,left=4pt,rotate=90,anchor=south] {$X$, one-way};
\draw[decorate,decoration={brace,amplitude=3pt}] (-0.92,-6.4) -- (-0.92,-4.25) node[lbl,midway,left=4pt,rotate=90,anchor=south] {Merkle tree};
\end{tikzpicture}
\caption{The key schedule of validator $V_1$, drawn with two instances of two outcomes; most of the 232 levels
are left out. $v_k$, $\sigma_k$ and $\ell_k$ belong to tag $T_k$, and $T_1$ is the tag $T'$ of Alice's bid.
Instance 100 has been decided with the outcome of $T_1$. Grey is what the release of $T_1$ reveals beside
$H(ek_1)$: the seed and the path of its leaf. Dashed nodes are erased. The member keeps only the node drawn with
a thick border, from which the seeds of instance 101 can still be derived and those of instance 100
cannot.}\label{fig:schedule}
\end{figure}

\para{Encryption.} The sender checks every fetched key against its member's commitment. The \emph{header} lists
the committees' tags and contains a digest of the policy and a digest of a context string that the application
chooses. The policy digest covers the formula and, for every member, its identifier, commitment and key hash.
Let $h$ be the digest of the header. The sender draws a 32-byte key $K$. Everything else is a function of $K$
and $h$.
\begin{itemize}
\item \emph{Shares.} $K$ is shared along the formula. A gate that needs $k$ of its $c$ children takes a
  polynomial of degree $k-1$ whose constant term is the gate's secret and whose other coefficients are
  $X(K \cat h \cat g)$ for the gate's number $g$. Child $j$ gets the value at $j$. The root's secret is $K$. Shares are
  vectors of 16 elements of $\GF(2^{16})$.
\item \emph{Encrypted shares.} Leaf $l$ of the formula has a share $\mathit{sh}_l$ for an atom with key $ek_l$.
  With $(c_l, \mathit{ss}_l) = \mathrm{Encaps}\bigl(ek_l;\, X(K \cat h \cat l)\bigr)$, its \emph{encrypted
  share} is
  \[ c_l \cat \bigl(\mathit{sh}_l + X(\mathit{ss}_l \cat h \cat l)\bigr), \]
  1,120 bytes. The second summand is the \emph{pad} of the encrypted share.
\item \emph{Body.} The body is encrypted under the key $X(K \cat h)$, with the header and all encrypted shares
  as associated data.
\end{itemize}
The ciphertext is the header, the encrypted shares in leaf order, a 32-byte commitment to the body key, and the
encrypted body. For one committee it is $168 + 1{,}120\,n$ bytes beside the plaintext. Alice's has seven
encrypted shares and is 8,049 bytes beside the bid (Figure~\ref{fig:formula}).

\begin{figure}[t]
\centering
% The bid of the introduction: 2 of 3 guardians and 3 of 4 validators.
\begin{tikzpicture}[x=1cm,y=1cm]
\tikzset{gate/.style={draw,rounded corners=2pt,inner sep=3pt,font=\scriptsize},
  wr/.style={draw,minimum width=9.4mm,minimum height=8.6mm,inner sep=1pt,align=center,font=\scriptsize}}
\node[gate] (top) at (4.05,0) {2 of 2};
\node[anchor=west,font=\scriptsize] at (4.6,0.02) {secret $K$};
\node[gate] (g) at (1.55,-1.0) {2 of 3};
\node[gate] (v) at (5.75,-1.0) {3 of 4};
\draw (top) -- (g) (top) -- (v);
\foreach \i/\x/\n/\s/\p in {1/0.45/{G_1}/grey/g,2/1.55/{G_2}/{}/g,3/2.65/{G_3}/grey/g,4/4.1/{V_1}/grey/v,5/5.2/{V_2}/grey/v,6/6.3/{V_3}/{}/v,7/7.4/{V_4}/grey/v} {
  \node[wr,\s] (w\i) at (\x,-2.2) {share \i\\for $\n$};
  \draw (\p) -- (w\i.north);
}
\draw[decorate,decoration={brace,mirror,amplitude=3pt}] (0,-2.75) -- (3.1,-2.75) node[lbl,midway,below=4pt,align=center] {committee 1, tag $T$\\guardians};
\draw[decorate,decoration={brace,mirror,amplitude=3pt}] (3.65,-2.75) -- (7.85,-2.75) node[lbl,midway,below=4pt,align=center] {committee 2, tag $T'$\\validators};
\begin{scope}[yshift=-4.25cm]
  \draw (0,0) rectangle (7.85,-0.5);
  \draw (1.15,0) -- (1.15,-0.5) (4.65,0) -- (4.65,-0.5) (6.3,0) -- (6.3,-0.5);
  \foreach \i in {1,...,6} \draw (1.15+0.5*\i,0) -- (1.15+0.5*\i,-0.5);
  \foreach \i in {1,...,7} \node[font=\scriptsize] at (0.9+0.5*\i,-0.25) {\i};
  \node[font=\scriptsize] at (0.575,-0.25) {header $h$};
  \node[font=\scriptsize] at (5.475,-0.25) {commitment};
  \node[font=\scriptsize] at (7.075,-0.25) {body};
  \node[lbl,anchor=north] at (2.9,-0.53) {seven encrypted shares of 1,120 bytes};
\end{scope}
\end{tikzpicture}
\caption{Alice's bid, encrypted to two of three guardians and three of four validators. Each gate shares its
secret among its children, and each leaf is one encrypted share under one member's key for its committee's tag.
The two committees share no key and no message. With the releases of the grey members both gates are satisfied
and $K$ can be recovered.}\label{fig:formula}
\end{figure}

\para{Release.} A member publishes a release for $T$ only after it has itself decided that the event of $T$
occurred: for a chain, after its own commit of the block that accepts the outcome. This is the rule of the
companion paper on release timing~\cite{arlynx2026when}; a seed attached to a Tendermint precommit could decrypt
ciphertexts for an outcome that is then not decided. A \emph{release} is $i$, $T$, the seed $\sigma$, the key
hash $H(ek)$, and the index and Merkle path of the leaf: $146 + 32d$ bytes in a tree of depth $d$, 594 bytes in
a key schedule of 10,000 tags. Anyone verifies it against the commitment by recomputing $\ell_T$ and hashing
along the path, with $d + 2$ calls of $H$ and no ML-KEM operation.

\para{Decryption.} A decryptor holds the policy and a list of releases, in any order, valid or not.
\begin{enumerate}[leftmargin=1.6em]
\item \emph{Admit.} A release counts for a committee position if its Merkle path verifies, its key hash is the
  policy's key hash for that member, and its seed regenerates exactly that key. Stop when the formula is
  satisfied.
\item \emph{Plan.} At each gate take the first $k$ satisfied children.
\item \emph{Reconstruct.} Decapsulate the planned leaves with the regenerated keys, remove the pads, and
  interpolate up to $K$.
\item \emph{Re-encrypt.} Recompute every encrypted share from $K$ and $h$, including those of members that
  never released, and require equality with the ciphertext, byte for byte.
\item \emph{Decrypt} the body.
\end{enumerate}

\para{Decisions and puncturing.} A \emph{decision source} stands for the chain. For each instance it accepts at
most one outcome, only on evidence of the instance's kind, and at a deadline it accepts, for an instance with no
accepted outcome, the outcome that the instance failed. A
\emph{decision} for an instance exists once the block that accepted its outcome is committed locally. Given a
decision, a member releases the seed of the accepted outcome and \emph{punctures} the instance. Its state is a
set of disjoint subtree roots. Puncturing replaces the root that covers the instance by the siblings along the
path to it and erases the rest, so that the member holds no node above any outcome of the instance.

\section{Design rationale}\label{sec:why}

\para{A key schedule under one Merkle root.} A member that never hears from a sender must have fixed its keys
before any sender needs them, one per event that a sender may choose. A list of such keys is the trivial
forward-secure scheme that Canetti, Halevi and Katz set aside for the length of its
keys~\cite{canetti2003forward}. The key schedule is that scheme with the secret keys derived from one master
secret and the public key compressed to a Merkle root: the commitment is 56 bytes whatever the number of tags,
where the public keys of 10,000 tags are 11.8\MB. The cost moves to the sender, who fetches a key and its path,
and to whoever serves them.

\para{Derandomized encryption and the re-encryption check.} A sender may be malicious. Suppose Alice's
ciphertext contained a malformed share in the encrypted share for $V_2$. Beside two guardians' releases, a
decryptor who held those of $V_1$, $V_2$ and $V_4$ would plan with the malformed share and fail, and one who
held those of $V_1$, $V_3$ and $V_4$ would decrypt the bid. Whoever orders the
releases would then determine whether the bid can be decrypted. Step~4 excludes this. Since every coefficient
and every coin is a function of $K$ and $h$, there is at most one ciphertext that a decryptor who reconstructs
$K$ accepts, and a ciphertext that is not it fails for every decryptor in the same way. The argument needs every
decryptor to reconstruct the same $K$, hence every admitted key to decapsulate what was encapsulated to it, and
ML-KEM decapsulation can fail. If one decryptor holds a seed whose key does not decapsulate the encapsulation that
step~4 recomputes from the $K$ of another, the first obtains a different $K$ and returns an error where the second
returns the plaintext. Two decryptors of one policy therefore return the same plaintext or the same error unless
such a \emph{failing leaf} exists (Result~\ref{res:agree}). FIPS~203 bounds the failure probability of one
encapsulation to an honestly generated ML-KEM-768 key by $2^{-164.8}$~\cite{nist2024fips203}; here the sender may
have generated the key, and the search for a failing leaf is bounded separately, in the random-oracle model
(Statement~\ref{stm:failingleaf}, and Appendix~\ref{app:failure} for the numbers). In a test with four
members at threshold two, all 60 ordered selections of two or more releases return the same error for a
malformed share; without the step the results differ. The step is the re-encryption check by which KEMs secure
against chosen-ciphertext attacks validate a ciphertext, applied to all encrypted shares. It costs one
encapsulation per leaf: of the 3.7\,ms that decryption took at $n = 100$, the 100 encapsulations are 1.4\,ms.

\para{Accountability of releases.} A release must be accountable, and the form of the leaf provides this. Three
kinds of evidence are accepted against a member.
\begin{itemize}
\item \emph{Equivocation}: two verified releases of one member for conflicting tags.
\item \emph{Duplicate leaf}: two leaf openings of one member for one tag at different indices. An honest tree
  has one leaf per tag.
\item \emph{Fraud proof}: one verified release whose seed does not regenerate a key with the committed hash.
\end{itemize}
The first two are checked with $H$ alone and the third with one key generation. Consider a release that
verifies against the commitment. If it is at the index of the published key it has that key's hash, and its
seed then either regenerates the key, so that it decrypts the shares encrypted under that key, or is a fraud
proof. If it is at another index it is one half of a duplicate leaf. So a verified release yields the
committed key, and decrypts the shares encrypted under it, or is evidence against its member. This completeness
direction holds directly by deterministic seed expansion and collision resistance above, while
Result~\ref{res:evidence} mechanizes the converse no-framing direction. The release rule excludes equivocation by an
honest member, since under it an honest member releases one
outcome per instance.

\para{Forward secrecy by puncturing.} If block 100 settles something other than batch $A$, Alice's bid must
remain confidential permanently. Under the release rule no honest validator ever releases $T'$. But a validator
that still held its master secret could be compelled to release $T'$ a year later. So $V_1$, on the decision of
instance 100, releases the seed of the outcome that occurred and erases every node from which the seed of $T'$
can be derived. (Figure~\ref{fig:schedule} shows the other case, in which $T'$ occurred and the seed of the
conflicting tag is the one that can no longer be derived.) A party that later obtains the whole state of $V_1$
learns the seed that is already public and the seeds of instances not yet decided, and nothing about $T'$: the
kept nodes and the released seed are computationally independent of the erased ones (Result~\ref{res:tree}).
This is the standard property of a punctured tree of pseudorandom
values~\cite{goldreich1986construct,boneh2013constrained,kiayias2013delegatable,boyle2014functional}. It holds for
members that erased. In a test, copies of $t$ states taken before the decision decrypt a ciphertext for an
outcome that was not decided, and copies of $t - 1$ do not. Erasure also depends on how memory is managed, and
not only on the data structure: a puncture that moves a node before wiping it leaves the node in the freed
buffer, and for a fresh master secret that node is the master secret. The library wipes each node where it is
stored, and a test allocator searches every freed block for the old values.

\para{The cost of one KEM ciphertext per member.} Of the 1,120 bytes of an encrypted share, 1,088 are an ML-KEM
ciphertext. Multi-recipient encryption with shared randomness would replace them by one shared part and about
128 bytes per member: 257\kB{} in place of 2.24\MB{} at $n = 2{,}000$. The known schemes do not fit. The
lattice scheme of Katsumata et al.\ encrypts one message to all recipients, and its proof needs every
recipient's key honest~\cite{katsumata2020scalable}. The model of Bellare et al.\ admits insiders only with keys
whose secret is known~\cite{bellare2003multi}. Here each member gets a different share, up to $t - 1$ secret
keys are revealed, and members register keys with no check of their form. We ran two attacks on the natural
scheme at ML-KEM-768 parameters, in a numerical model. Three members with chosen public keys recover the shared
randomness and every other member's share. With honest keys, 1,024 members whose secret keys are revealed
recover it by least squares, and at $n = 2{,}000$ with $t = 1{,}334$ that is below the threshold
(Appendix~\ref{app:shared}). Stock ML-KEM schedules therefore use one KEM ciphertext per member. Breaking the
$1{,}120\,n$-byte ceiling requires changing either the transport or the lattice parameters: delivering per-member wraps
point to point (which caps option-free thresholds at $t \le n - 2f$), running an interactive threshold
IBE~\cite{arlynx2026master}, or lifting to a 25--27-bit common-matrix Module-LWE ring with zero-slack registration
proofs and noise flooding (Construction~S, Section~\ref{sec:mempool}).

\section{Secrecy under adaptive corruption after the ciphertext}\label{sec:late}

\para{Adversary and admissible corruptions.} The adversary corrupts members and obtains their state, registers
keys of its choice for them, and sees every release. We call an atom \emph{opened} when the adversary holds its
seed. A released seed is public, so the atoms of events that occurred are opened whoever the member is. Secrecy
can be required only while the opened atoms do not satisfy the formula. For Alice's bid, suppose that block 100
settles batch $A$ and all four validators release. The adversary may then also corrupt one guardian of its
choice. A second guardian satisfies the formula, and everyone can then decrypt the bid.

If the opened set is fixed before the keys exist, secrecy is the known static result for
share-and-encrypt~\cite{reyzin2018turning}, here for a formula, for keys that the adversary registers, for
coins derived from $K$, and for seeds from the members' trees (Result~\ref{res:static}). The oracle on $(K, h)$
that yields coefficients, coins and body key is a random oracle, and the proof replaces its value at the
challenge point by fresh randomness.

That is not the setting of this construction. Releases and corruptions occur after ciphertexts exist: which
guardian to corrupt can be chosen with Alice's ciphertext in hand. This is selective opening on the receiver
side, where the adversary sees ciphertexts and then opens decryption keys, and for it IND-CPA security does not
suffice in general~\cite{bellare2011standard}.

\para{Non-committing encrypted shares.} The difficulty with opening a key after the ciphertext is that the
ciphertext has already determined what the key decrypts to. An encrypted share does not determine its share.
Its pad is the value of a random oracle at a point that contains the KEM secret $\mathit{ss}_l$, so until that
point is queried the second part of the encrypted share is uniform and independent of $\mathit{sh}_l$. A game
can therefore publish uniform values in place of the masked shares and choose each share later. When an atom is
opened, the adversary learns the seed, can decapsulate $c_l$ and may query the pad, and the game answers with
the second part of the encrypted share minus the share that it now chooses. For a leaf whose atom is never
opened, querying the pad requires computing $\mathit{ss}_l$ from $ek_l$ and $c_l$, which IND-CPA security
excludes. An encrypted share is thus non-committing in the random-oracle model, the property from which
security under receiver opening is obtained in general~\cite{hazay2015selective,yang2020possibility}. The proof requires no more
than IND-CPA security of the KEM: no party decapsulates on request, and the reduction plays the sender and
knows every KEM secret but the one at its own leaf.

The shares that the game chooses after the fact must be consistent with a sharing of some key. They are,
because the set that is opened at the end does not satisfy the formula, and a sharing along a formula is
perfectly private against such a set. The proof distinguishes cases by the final opened set, at no loss, and
takes a union bound over the leaves. Nothing is guessed: neither the opened set nor which seed remains
unopened. The oracle on $(K, h)$ is treated as in the static case. Its value at the challenge point is fresh
until that point is queried, and querying it requires knowing $K$, which the opened shares do not determine.

\para{Corruption of tree nodes.} Corrupting a member returns the tree nodes that it holds, and every seed below
a node can be derived from it. In the game the adversary asks for any seed, or for any single node of any
honest member's tree, and is refused only when the atoms that the node covers, with those already opened, would
satisfy the formula. A node covers the atoms below it, whose seeds it derives, and in the model also every atom
above it. No state of a member holds a node below the node of a key, so a corruption is never refused on account
of an atom above a node. A corruption is one such query per node that the member holds, so an atom whose path
the member erased earlier is not opened by corrupting it. Each reduction is for one leaf, hence for one fixed
position in one tree, and needs that tree without one seed. That is Result~\ref{res:tree} at a fixed position,
so the loss that a puncture point chosen by the adversary would bring~\cite{fuchsbauer2014adaptive} does not
arise.

This gives Result~\ref{res:late}. Let $O_0$ be the set of atoms opened from the start, and $q_P$ and $q_D$
the numbers of queries to the pad oracle and to the oracle on $(K, h)$. The bound takes KEM secrets and message keys to be
uniform among $2^{256}$ values. Apart from the terms for the published
seed hashes, which are given below, the advantage is at most
\begin{equation}\label{eq:late}
  \sum_{b}\,\sum_{l \notin O_0} \Bigl(\Adv^{\mathrm{cpa}}_{l,b} + \Adv^{\mathrm{tree}}_{l,b}
   + \frac{q_P}{2^{256}}\Bigr) + \frac{2 q_D}{2^{256}} + \Adv^{\mathrm{body}} ,
\end{equation}
where $b$ ranges over the two values of the challenge bit and $l$ over the leaves whose atom is outside $O_0$. The loss is
linear in the number of leaves, and no computational term is multiplied by a number of queries. For Alice's
ciphertext, with nothing opened at the start, that is fourteen IND-CPA advantages.

\para{The published seed hash.} A member serves $H(\sigma)$ beside each key, so that a release can be verified
with hashing alone. The games above show the adversary the keys and nothing else of an unopened seed, and a
hash of the seed is additional information. It does not help the adversary, because of how the standard derives
its keys. The 64-byte seed has two
halves. The encapsulation key is a function of the first. The second half, $z$, goes into the decapsulation
key, where it serves only to compute the value that decapsulation returns on a malformed
ciphertext~\cite{nist2024fips203}. So while nobody decapsulates under a key, $z$ is uniform and hidden, and a
random oracle evaluated on the seed reveals nothing until it is queried at a point that contains $z$. With $a$
atoms in the policy, each counted once however many leaves hold it, $a'$ of them unopened, and $q_H$ queries to
the seed hash, the static theorem gains the term
$2 a' (a + q_H)/2^{256}$ and no lattice assumption (Result~\ref{res:static}). Result~\ref{res:late} treats the
seed hash in the same way, as a random oracle that the adversary queries before and after the ciphertext: for
each atom outside $O_0$ the bound~\eqref{eq:late} gains $2(a + q_H)/2^{256}$ and, for each challenge bit, the
tree's terms for the path to that atom.

The argument requires that nobody decapsulates under a key before its seed is released. That holds for every
key of Section~\ref{sec:scheme}. A key under which its member decapsulates ciphertexts that others sent has a
published function of $z$ beside a decapsulation oracle, and the argument does not cover that pair. Such keys
occur in the extensions of this paper (Appendix~\ref{app:sum}, Section~\ref{sec:mempool}), and none of them has
a seed hash: in the place of $H(\sigma)$ its leaf contains a fixed value or the hash of a signature key, and a
sender rejects a leaf of that kind that contains anything else.

\para{Quantum random-oracle queries.} When the adversary queries $H$, $X$ and ML-KEM's internal hash $G$ in quantum
superposition, two obstacles break a naive translation of~\eqref{eq:late}. First, the challenger cannot leave a pad
undefined and program it lazily after an opening. Second, treating ML-KEM as a black-box KEM incurs a square-root
one-way-to-hiding (O2H) loss inside ML-KEM's own QROM key-indistinguishability proof, and nesting that square root
inside a second O2H square root for the wrap pad yields a fourth-root bound that is vacuous at $q = 2^{64}$ queries.

Opening ML-KEM one layer to its underlying public-key encryption scheme $\mathrm{K\text{-}PKE}$ avoids the nested root
and eliminates any factor in the number of openings (Appendix~\ref{app:qrom}). At the moment the challenge ciphertext
is formed, the derivation bundle $\rho(K, h)$, ML-KEM's hash input $g_l = \mathrm{cn}_l \cat H(ek_l)$, and the wrap
pad input $x_l = (\text{``wrap''}, \mathit{ss}_l, h, l)$ for each leaf $l \notin O_0$ have 256 bits of min-entropy
from $K$, $\mathrm{cn}_l$ and $\mathit{ss}_l$; tight adaptive reprogramming~\cite{grilo2021tight} replaces all
$1 + 2L'$ values by fresh randomness at additive cost
$\varepsilon_{\mathrm{rep}} = (1 + 2L')(\sqrt{q_0 \cdot 2^{-256}} + q_0 \cdot 2^{-257})$ over the $q_0$ pre-challenge
queries. From the challenge onward, a windowed semi-classical O2H reduction~\cite{ambainis2019semiclassical} answers
in-window queries with the pre-challenge oracle and closes each leaf's window—restoring the challenge value at zero
cost—when its atom opens. Because the reduction to $\mathrm{K\text{-}PKE}$ IND-CPA holds both candidate coin messages
$(m_0, m_1)$, it implements the semi-classical membership check at $g_l$ coherently without measuring a random query.
For query depth $d = d_0 + d_1 \le q = q_0 + q_1$, $L'$ unopened leaves and $A'$ unopened atoms, the QROM advantage
satisfies (proved on paper, Appendix~\ref{app:qrom}):
\begin{multline}\label{eq:qrom}
  \Adv \;\le\; \Adv^{\mathrm{body}} \\
  {} + \sum_{b \in \{0,1\}} \Bigl(
    2\sqrt{(d+1) P_{\sigma,b}} + \varepsilon_{\mathrm{rep}} + 2\sqrt{(d_1+1) P_{2,b}}
  \Bigr),
\end{multline}
where $P_{\sigma,b} \le 4q A'\, 2^{-256} + \sum_{a \notin O_0} \Adv^{\mathrm{tree}}_{\sigma,a,b}$ and
$P_{2,b} \le 4q_1(1 + L')\, 2^{-256} + \sum_{l \notin O_0} (\Adv^{\mathrm{cpa\text{-}kpke}}_{l,b} +
\Adv^{\mathrm{tree}}_{l,b})$. Unlike the generic QROM selective-opening bound of Pan and Zeng~\cite{pan2023selective},
which scales as $(n_{\mathrm{op}} + 1)^2 q \sqrt{\Adv^{\mathrm{ow}}}$, \eqref{eq:qrom} has no factor in the number of
openings and achieves $\sqrt{d \cdot \Adv^{\mathrm{cpa\text{-}kpke}}}$. At $q = d = 2^{64}$ and $L' = A' = 7$, the
statistical terms sum to $2^{-58.5}$ ($2^{-56.5}$ at $L' = 128$) and the $\mathrm{K\text{-}PKE}$ term is $2^{-44.6}$
when each leaf's IND-CPA advantage is at most $2^{-160}$ ($2^{-43.6}$ combined if each tree-step advantage is also
$2^{-160}$).

\section{Per-ticket keys and omitted transactions}\label{sec:tickets}

\para{Omitted transactions under one key per event.} Suppose Alice's bid is an order for the batch that block
100 settles. The block settles the batch and omits her order: it arrived late, or the proposer dropped it. The
validators release $T'$, and the seed that decrypts the orders in the block decrypts hers. Her order has been
disclosed and not executed. Identity-based schemes behave the same way, since one identity key decrypts every
ciphertext under the identity. The requirement is that an order which the decided block does not list remains
confidential. Choudhuri et al.\ call this pending transaction privacy and achieve it with batched threshold
encryption, from pairings and after a key generation~\cite{choudhuri2024mempool}.

\para{A key per ticket.} A \emph{ticket} is a reservation, recorded on the chain, of a place in a later block;
the term is that of the proposal discussed in Section~\ref{sec:mempool}~\cite{herold2026towards}. A
\emph{ticketed} tag has $M$ keys per member in place of one, $M$ a power of two,
4,096 by default. The node of ticket $j$ is the tag's node followed by the bits of $j$, and its seed and key are
derived from that node as before. A sender reserves a ticket and encrypts to that ticket's keys. The event is
now ``this ticket is on the list of the decided block''. A member reads the list and never a ciphertext. It
releases the \emph{cover} of the list, the smallest set of tree nodes whose leaves are exactly the listed
tickets, and punctures the whole instance. No node of a cover lies above an unlisted ticket (machine-checked,
Statement~\ref{stm:cover}), so no release derives an unlisted seed, and after the puncture nothing that the
member holds does either. Figure~\ref{fig:lane} follows eight tickets, with Alice's order on ticket~3.

\begin{figure}[t]
\centering
% One member's tree for one ticketed tag, eight tickets. Listed: 0,1,2,4,5.
\begin{tikzpicture}[x=1cm,y=1cm]
\tikzset{
  nd/.style={draw=black!55,densely dashed,circle,minimum size=3.6mm,inner sep=0pt},
  cov/.style={draw,solid,circle,minimum size=3.6mm,inner sep=0pt,fill=black!30,line width=1pt},
  tk/.style={draw=black!55,densely dashed,minimum width=6mm,minimum height=4.6mm,inner sep=0pt,font=\scriptsize},
  op/.style={draw,solid,minimum width=6mm,minimum height=4.6mm,inner sep=0pt,font=\scriptsize,fill=black!14}}
\def\tx#1{2.5+0.775*#1}
\foreach \j/\s in {0/op,1/op,2/op,3/tk,4/op,5/op,6/tk,7/tk} \node[\s] (t\j) at ({\tx{\j}},0) {\j};
\node[cov] (a0) at ({\tx{0.5}},0.95) {};
\node[nd] (a1) at ({\tx{2.5}},0.95) {};
\node[cov] (a2) at ({\tx{4.5}},0.95) {};
\node[nd] (a3) at ({\tx{6.5}},0.95) {};
\node[nd] (b0) at ({\tx{1.5}},1.7) {};
\node[nd] (b1) at ({\tx{5.5}},1.7) {};
\node[nd] (c) at ({\tx{3.5}},2.4) {};
\node[draw,line width=1pt,minimum width=6.8mm,minimum height=5.4mm,fill=black!30,font=\scriptsize,inner sep=0pt] at (t2) {2};
\draw (a0) -- (t0) (a0) -- (t1) (a2) -- (t4) (a2) -- (t5);
\draw[black!55,densely dashed] (a1) -- (t2) (a1) -- (t3) (a3) -- (t6) (a3) -- (t7) (b0) -- (a0) (b0) -- (a1) (b1) -- (a2) (b1) -- (a3) (c) -- (b0) (c) -- (b1);
\node[lbl,anchor=west] at ({\tx{3.5}+0.25},2.42) {node of the tag};
\node[lbl,anchor=west] at (0,0) {ticket};
\foreach \y/\t in {-0.6/{1. request},-1.0/{2. certificate},-1.65/{3. submission},-2.05/{on the decided list},-2.7/{seed after release}} \node[lbl,anchor=base west] at (0,\y-0.08) {\t};
\foreach \j in {0,...,5} {\node[lbl,anchor=base] at ({\tx{\j}},-0.6-0.08) {yes};\node[lbl,anchor=base] at ({\tx{\j}},-1.0-0.08) {yes};}
\foreach \j in {6,7} {\node[lbl,anchor=base] at ({\tx{\j}},-0.6-0.08) {--};\node[lbl,anchor=base] at ({\tx{\j}},-1.0-0.08) {--};}
\foreach \j in {0,1,2,4,5} {\node[lbl,anchor=base] at ({\tx{\j}},-1.65-0.08) {yes};\node[lbl,anchor=base] at ({\tx{\j}},-2.05-0.08) {yes};\node[lbl,font=\scriptsize\bfseries,anchor=base] at ({\tx{\j}},-2.7-0.08) {public};}
\foreach \j in {3,6,7} {\node[lbl,anchor=base] at ({\tx{\j}},-1.65-0.08) {--};\node[lbl,anchor=base] at ({\tx{\j}},-2.05-0.08) {--};\node[lbl,anchor=base] at ({\tx{\j}},-2.7-0.08) {erased};}
\draw[densely dotted] (0,-1.32) -- (8.25,-1.32);
\node[lbl,anchor=east,fill=white] at (1.6,-1.32) {cutoff height};
\draw (0,-2.37) -- (8.25,-2.37);
\end{tikzpicture}
\caption{A ticketed tag with eight tickets, at one member. Tickets 0 to 5 are reserved, and the order on
ticket~3 is omitted from the block. The cover of the list $\{0,1,2,4,5\}$ is the three dark nodes, and they are
all that the member releases. No dark node lies above ticket~3, so its order remains confidential once the
member has erased the dashed nodes.}\label{fig:lane}
\end{figure}

The tag's leaf commits to two trees, one over $H(j \cat \sigma_j)$ and one over $H(j \cat H(ek_j))$. A release
is verified against the first: derive the seeds below the cover nodes, hash them, and compute the root with the
sibling hashes that the cover does not supply. A sender's fetched key is checked against the second. With one
tree over key hashes, verifying a cover of 1,024 tickets would cost 1,024 key generations per member.

A release is 91 bytes, plus 37 per cover node and 32 per proof hash and per level of the key schedule. A prefix
of 1,024 tickets is one node, 192 bytes. The same number of tickets scattered at random is about 892 nodes and
82\kB{} per member. Tickets are therefore issued lowest first, so that a block that takes what was reserved
releases a prefix. The first omitted order adds about 0.7\kB{} to every member's release, and further
ones about 0.2 to 0.3\kB{} each (Appendix~\ref{app:tickets}).

\para{Exclusive reservation of a ticket.} The keys of a listed ticket are released to everyone. If two parties
could claim one ticket, the second would have it listed with a ciphertext of its own and decrypt the first
party's order. A ticketed instance therefore records three steps, all but the last before a \emph{cutoff}
height.
\begin{enumerate}[leftmargin=1.6em]
\item \emph{Request.} A reservation specifies a ticket and a \emph{holder}, the hash of a one-time signature
  key. The chain charges for it and then reserves the ticket for that holder.
\item \emph{Grant certificate.} A quorum of the instance's \emph{acknowledgers}, $t_a$ of $m_a$ with
  $2 t_a > m_a$, signs the block's grants. An honest acknowledger signs one holder per ticket.
\item \emph{Submission.} The holder's key signs the reservation and a ciphertext whose header contains that
  ticket. The chain accepts one submission per ticket.
\end{enumerate}
The decided list is the set of tickets of the accepted outcome that have a submission. The charge precedes the
acknowledgment. A request reserves a ticket in an honest acknowledger's view, so if requests cost nothing, anyone
could reserve every ticket of an instance for holders that never submit, and so block the instance without
paying. Two grant certificates that give one ticket to two holders
each carry a quorum, the quorums intersect, and one grant of each identifies the acknowledgers that signed
both. The one-time signature is hash-based, 608 bytes, and a submission adds 686 bytes to its
ciphertext~\cite{hulsing2022sphincsc}.

\para{Secrecy of an excluded ticket.} The adversary fixes a set of corrupted members that does not satisfy the
policy, and sees every ticket key and every seed-leaf hash of every honest member for the tag. It chooses a
ticket and two messages. After it has seen the ciphertext it chooses the instance's outcome and the list. It
receives every honest member's release, and then every honest member's remaining state. Its guess does not
count if the list includes its ticket. Its advantage is at most the sum, over the $M$ tickets, of the static
bound for that ticket (Result~\ref{res:ticket}). The reduction for ticket $j$ holds every node beside the paths
to $j$, computes from them every other seed, every cover that omits $j$ and every kept state, and stops if the
adversary chooses another ticket. No guess is sampled, so the loss is at most a factor $M$, and the choice of
outcome and list after the ciphertext costs nothing.

\begin{table*}[t]
\caption{Herold's encrypted-mempool requirements~\cite{herold2026towards} across our three silent-setup tiers:
code-indexed stock ML-KEM schedules (Construction~A), possession-voted private key delivery, and common-matrix
Module-LWE with sliced wraps (Construction~S).}\label{tab:req}
\centering\small
\begin{tabularx}{\textwidth}{@{}>{\RR}p{3.1cm}>{\RR}p{2.4cm}>{\RR}X@{}}
\toprule
Requirement & Met & Remarks \\
\midrule
Post-quantum & yes & Stock FIPS~203 ML-KEM-768 (Construction~A and private delivery) or rank-5 Module-LWE with
  hash-based Ligero key proofs (Construction~S), plus SHAKE256, Keccak-256 and ML-DSA-65~\cite{nist2024fips204} or
  WOTS+C~\cite{hulsing2022sphincsc}. Construction~A's secrecy bound extends to the QROM~\eqref{eq:qrom}. \\
Silent setup, so that the committee can rotate & yes, among members & Zero inter-member messages. Construction~A posts
  one 56-byte root per member (tables served by mirrors: 249--303\kB{} at $n = 128$). Construction~S posts 8.0--8.6\kB{}
  of column pairs plus 13.2--14.3\kB{} amortized Ligero proof per member per active batch. \\
Each member computes its part alone & yes & One seed or ticket cover (Construction~A), one 640\,B short vector
  per block hash (Construction~S), or signed delivered keys after one sender message (private delivery). \\
Public combination & yes & Construction~A: 5\,ms per ticket at $n = 128$. Private delivery: 0.4\,ms plus 0.3\,ms
  re-encryption check. Construction~S: 7.7\,ms key combination once per block plus 3.8\,ms per transaction. \\
Threshold a parameter & exact in A; short ramp in S; capped in private delivery & Construction~A and
  Construction~S reconstruct at $t = n - f$, which is 86 at $n = 128, f = 42$ and is $2f+1$ when $n = 3f+1$. In
  Construction~S privacy ends below reconstruction: the key is hidden from $t - 16$ shares in 4-byte mode (70) and,
  with 128 bits of residual entropy, from $t - 8$ in 10-byte ROM mode (78). Option-free private delivery is capped at
  $t \le n - 2f$ ($t = f+1 = 43$ at $n = 128, f = 42$). \\
Bandwidth & \textbf{yes} in S \& private delivery; \textbf{no} in public A & Public Construction~A: 143.6\kB{} per
  ciphertext at $n = 128$ ($1{,}120\,n$\,B). Private delivery: 4.3\kB{} public + 2.1\kB{} point-to-point per member.
  Construction~S: \textbf{2.61\kB{}} public ciphertext (4-byte ramp wraps) or \textbf{3.54\kB{}} (10-byte ROM wraps) at
  $n = 128$, zero point-to-point messages. \\
Same-slot twin-block equivocation & closed in code-indexed A, S \& private delivery & Reed--Solomon
  \texttt{CodeIndex} bounds cross-block key agreement to $\le k - 1$, closing twin-block equivocation under collision
  resistance in stock ML-KEM and Construction~S alike. \\
No batch decryption needed & yes & Per-ticket cover (ticketed A), per-block vector opening all included tapes
  (Construction~S, with prepaid 1-keyset-per-slot \texttt{Void} disputes or one succinct proof per block), or
  per-ticket key (private delivery). \\
\bottomrule
\end{tabularx}
\end{table*}

\para{Evidence.} An opening of one ticket's seed with its Merkle path is 535 bytes. It is evidence against its
member if the ticket is outside the decided list or belongs to an outcome that was not decided. Two different
covers from one member for one tag are not evidence and cannot be: anyone who holds an honest release can
compute from it a different cover, of the same tickets or of fewer.

As before, the statements of this section concern members that erased. In the test every member processes the
decision of an instance with one reserved ticket omitted, and every exported state is then given to the
adversary. Each state reports that the instance is punctured, and the excluded order cannot be decrypted. Copies
of $t$ states taken before the release decrypt it.

\section{An encrypted mempool for Ethereum}\label{sec:mempool}

\begin{figure*}[t]
\centering
% The Ethereum flow with private key delivery, one ticket at index j of block B_0 in slot s.
\begin{tikzpicture}[x=1cm,y=1cm]
\tikzset{act/.style={draw,align=left,inner sep=3pt,font=\scriptsize,fill=white},
  blk/.style={draw,line width=1pt,align=center,inner sep=3.5pt,font=\scriptsize,fill=black!14}}
\foreach \y/\t in {0/{Chain},-1.55/{Voting committee},-3.1/{Sender},-4.8/{Members, $n$}} {
  \node[anchor=west,font=\footnotesize] at (0,\y) {\t};
  \draw[black!35] (2.5,\y) -- (17.35,\y);}
\draw[densely dotted,line width=0.8pt] (9.42,0.65) -- (9.42,-5.4);
\node[lbl,anchor=south] at (9.42,0.65) {deadline};
\node[blk] (b0) at (3.35,0) {$B_0$, slot $s$\\ticket at $j$};
\node[blk] (b1) at (11.75,0) {$B_1$\\bitfield};
\node[blk] (b2) at (15.95,0) {$B_2$\\$K$ of each seen ticket;\\transactions, in ticket order};
\node[act] (f) at (3.85,-3.1) {fetches the $n$\\keys for $(s,j)$};
\node[act] (e) at (6.2,-3.1) {draws $K$, encrypts};
\node[act] (h) at (6.6,-4.8) {six checks; signs a\\possession statement};
\node[act] (v) at (10.15,-1.55) {votes: seen\\in time or not};
\node[act] (r) at (13.65,-4.8) {$B_1$ confirmed: signs $k_i$\\of the seen tickets,\\erases the slot's keys};
\node[act] (o) at (15.95,-2.35) {anyone with $t$ keys:\\recovers $K$, checks};
\draw[->] (b0.south) -- (b0.south |- f.north);
\draw[->] (f) -- (e);
\draw[->] (e.north) |- node[lbl,fill=white,pos=0.72,above=1.5pt,align=center] {public ciphertext,\\$32$ bytes per member} (v.west);
\draw[->,densely dashed] (e.south) -- node[lbl,fill=white,right=2pt,align=left] {to each member $i$:\\a delivery with $k_i$} (e.south |- h.north);
\draw[->] (v.east) -| (b1.south);
\draw[->] (h.east) -| node[lbl,fill=white,pos=0.2] {possession statements} ([xshift=0.25cm]b1.south);
\draw[->] (b1.east) -| (r.north);
\draw[->] (r.east) -| node[lbl,fill=white,pos=0.75] {signed $k_i$} (o.south);
\draw[->] (o) -- (b2);
\end{tikzpicture}
\caption{One encrypted transaction with private key delivery. The sender sends one public ciphertext and one
delivery to each member, all between $B_0$ and the deadline. A bit in $B_1$ needs the committee's votes and
enough signed possession statements. The members release only after $B_1$ is confirmed, and $B_2$ contains one
32-byte $K$ per seen ticket.}\label{fig:mempool}
\end{figure*}

\para{Herold's proposal.} Herold sketches an encrypted mempool from a threshold identity-based encryption
scheme without batch decryption~\cite{herold2026towards}. A ticket is included in a block $B_0$ and fixes a
later block for execution. Only then does the sender encrypt, to the identity given by the hash of $B_0$. A
committee of the chain votes, per ticket, on whether it saw a valid encrypted transaction by a deadline. The
next block $B_1$ commits to a bitfield of the tickets that were seen, within bounds set by those votes. The
threshold committee then releases shares of the identity key, and $B_2$ contains the key and the decrypted
transactions in ticket order. The post assumes a threshold committee of 128 or 256 members and lists its
requirements for the scheme (Table~\ref{tab:req}). It is a design sketch and states the reason: ``we know of no
threshold IBE scheme that meets our requirements --- post-quantum security in particular''.

\para{Instantiation.} The identity ``hash of $B_0$'' becomes the pair of the slot $s$ of $B_0$ and a ticket
index. Each committee member holds one ticketed tag per slot of its period, and the ticket at index $j$ of the
block of slot $s$ is ticket $j$ of that instance. The block's own list assigns the tickets, so no acknowledger
signs a grant certificate. The sender fetches the $n$ keys for $(s, j)$, checks them, and encrypts a 32-byte
key to $t$ of $n$ under the context $H(\text{hash of } B_0 \cat j \cat \text{ticket})$. The transaction itself
is sent beforehand as a ticket-committed symmetric ciphertext sidecar, as the post proposes, so only the
32-byte key encapsulation and the 608-byte WOTS+C ticket-spending signature sit on the half-slot critical path
(3,216\,B in total in Construction~S ramp mode, 4,144\,B in its adaptive-ROM mode). The bitfield is the instance's outcome. A
member releases the cover of the set bits once it holds $B_1$ as confirmed, and erases the instance. Otherwise
it signs a refusal bound to $B_1$'s beacon block hash and keeps the instance, so that the key can follow in a
later block without allowing a rejected-block refusal to be replayed. $B_2$ contains $t$ releases that are
exactly the cover of the bitfield, or more than $n - t$ refusals; if $B_1$'s beacon header was confirmed and
attested while its execution payload was rejected (so shares for $B_0$ may already be public), the recovery
block carries both $B_{-1}$'s and $B_0$'s releases (or $B_0$'s refusal certificate) and executes both batches
back-to-back top-of-block before ordinary transactions, bounding prepaid \texttt{Void} dispute keysets in a
recovery block to at most two batches (110.4\kB{}, 4.42\,M gas). A member erases an instance
that it has not released when the payload of $B_0$ is rejected, when a chain with no block in slot $s$ is
finalized, or when a run of slots without a key voids the pending tickets.

A prototype runs this flow on a model chain with seven members at threshold five, without fork choice, gossip
or gas. Three points required additions. A submission does not identify a block, so the context in the header
is what binds a ciphertext to its block. The threshold must be the protocol's and not the sender's, since the
chain must decrypt what it promised to execute. And a validator that checks $B_2$ re-encrypts every share, so
it needs the published keys of the members that did not release: up to 3.2\MB{} per slot at $n = 128$ with 64
encrypted transactions.

\para{Requirements.} Table~\ref{tab:req} lists them. All are met but one. Two properties go beyond what the
post's scheme would give. A ticket whose bit is not set remains confidential, where one identity key decrypts
every ciphertext under the block hash. And once the members have erased the instance, a ticket whose block was
voided or orphaned cannot be decrypted by any number of corrupted members, where a share of an identity-based
master key decrypts for every identity for as long as it exists.

\para{Bandwidth.} In stock ML-KEM schedules (Construction~A), the one unmet requirement is ciphertext size: 1,120 bytes
per member in every encrypted transaction, 143.6\kB{} at 128 members and 286.9\kB{} at 256 (1.1\,GB across $10^6$
validators). Hall-Andersen, Simkin and Wagner share to a sampled virtual committee of 500 entries of 860 bytes, adding
about 431\kB{} of post-quantum overhead for any committee size at $< n/3$ corruptions~\cite{hallandersen2025silent}
(larger than Construction~A up to $n = 384$, with a soft threshold and per-ciphertext partial decryptions;
Section~\ref{sec:related}), while our interactive lattice threshold IBE produces 74.4\kB{} ciphertexts at the cost of
an interactive Gaussian pool per identity~\cite{arlynx2026master}. Before introducing Construction~S, which reduces
public ciphertexts to 2.61\kB{} at $n = 128$ under silent setup, we resolve two structural problems in the stock
ML-KEM mempool itself: same-slot proposer equivocation, and the exact threshold ceiling of private key delivery.

\subsection{Reed--Solomon code-indexed schedules close twin-block equivocation}\label{sec:codeindex}

\para{The twin-block attack under slot-and-index keys.} Herold takes the hash of $B_0$ as the IBE identity so that any
reorganization invalidates ciphertexts encrypted for the orphaned block. Indexing committed keys by $(s, j)$ achieves
this across different slots, since an orphaned slot receives no release, and fails within a single slot: a proposer
who signs two blocks $B_0 \ne B'_0$ for slot $s$ (incurring an initial slashing penalty of only $1/4096$ of effective
balance~\cite{ethereum2026specs}) can show $B_0$ privately to a victim with ticket $j$, wait for the victim's
ciphertext, and publish $B'_0$ with the proposer's own ticket at index $j$. Every honest member releases $(s, j)$ for
$B'_0$, disclosing the victim's unexecuted transaction.

At first sight, closing this non-interactively with pre-committed ML-KEM keys appears impossible by pigeonhole: each
member commits to finitely many keys $L$ in slot $s$ before $B_0$ exists, whereas the proposer chooses both block
hashes from $2^{256}$ strings, so two blocks must collide at a member's key. That single-member pigeonhole is
harmless, because one colliding leaf exposes \emph{one} share while decryption requires $t$. To read the victim's
ciphertext after corrupting $f$ members, the proposer must find two block hashes whose selected leaves coincide at
$t - f$ honest members simultaneously.

\para{Polynomial evaluation turns equivocation into root counting.} Equip the $n$ committee members with distinct
public points $\alpha_1, \dots, \alpha_n \in \GF(2^m)$ ($2^m \ge n$), let each member commit to $L = 2^m$ ML-KEM-768
leaves below slot $s$ (still under one 56-byte epoch Merkle root), and map any slot-and-block identity $(s, \mathit{id})$
via a collision-resistant 256-bit hash $H(s, \mathit{id}) = (m_0, \dots, m_{k-1}) \in \GF(2^m)^k$ with
$k = \lceil 256/m \rceil$ to the degree-$(k-1)$ Reed--Solomon evaluation (\texttt{CodeIndex}):
\begin{equation}\label{eq:codeindex}
  y_i(s, \mathit{id}) = P_{H(s,\mathit{id})}(\alpha_i),\;
  P_m(X) = \sum_{j=0}^{k-1} m_j X^j .
\end{equation}
Geometrically, for $k = 2$, each block digest defines a line over $\GF(2^m)$ and member $i$ selects the key on that
line at abscissa $\alpha_i$; two distinct lines meet in at most one point, regardless of how an adversary chooses
them. In general, write $\mathrm{Agr}(\mathit{id}, \mathit{id}') = \{\,i \in [n] : y_i(s, \mathit{id}) =
y_i(s, \mathit{id}')\,\}$.

\smallskip\noindent\textbf{Proposition 1} (\emph{Reed--Solomon agreement bound vs.\ independent hashing}).
\emph{(i)~Code form.} Under~\eqref{eq:codeindex}, if $H(s, \mathit{id}) \ne H(s, \mathit{id}')$ then
$|\mathrm{Agr}(\mathit{id}, \mathit{id}')| \le k - 1$. If each honest member releases at most one leaf in slot $s$
(for canonical block $\mathit{id}_1 \ne \mathit{id}^*$) and punctures the slot node, an adversary adaptively
corrupting at most $f$ members holds at most $f + k - 1$ shares of $\mathit{id}^*$; when $t \ge f + k$, twin-block
confidentiality reduces directly to Result~\ref{res:late} (in its per-(key, position) form) plus collision resistance
of $H$.
\emph{(ii)~Hash form.} Under independent per-member hashing $y_i = H'(i, s, \mathit{id}) \bmod L$ in the random-oracle
model, a proposer making $Q$ queries prepares $\binom{Q}{2}$ candidate pairs and chooses its $f$ corruptions
\emph{after} observing where two candidates agree, yielding collision probability up to
$\tfrac{1}{2}Q(Q-1)\Pr[\mathrm{Bin}(n, 1/L) \ge t - f]$.

\smallskip\emph{Proof.} For~(i), $P_{H(s,\mathit{id})} - P_{H(s,\mathit{id}')}$ is a nonzero polynomial of degree at
most $k - 1$ over $\GF(2^m)$ and vanishes at at most $k - 1$ distinct points $\alpha_i$. An uncorrupted member $i$
releases $y_i(s, \mathit{id}_1)$ and erases all other leaves of slot $s$, exposing $y_i(s, \mathit{id}^*)$ if and only
if $i \in \mathrm{Agr}(\mathit{id}^*, \mathit{id}_1)$, so at most $f + |\mathrm{Agr}(\mathit{id}^*, \mathit{id}_1)| \le
f + k - 1 < t$ leaves of $\mathit{id}^*$'s policy ever open. For~(ii), any two distinct queried identities induce
independent uniform vectors in $[L]^n$, agreeing at $a \ge t - f$ of the $n$ positions with probability
$\Pr[\mathrm{Bin}(n, 1/L) \ge a]$; corrupting $f$ non-agreeing positions afterwards exposes $f + a \ge t$ shares, and
summing over $\binom{Q}{2}$ pairs gives the bound (tight up to constants in pair-search experiments,
Appendix~\ref{app:mempool}).\qed

\smallskip Both factors in Proposition~1(ii) matter concretely. At $n = 128, f = 42, t = 86$ and $L = 32$, a static
single-pair tail $\Pr[\mathrm{Bin}(86, 1/32) \ge 44] = 2^{-139.5}$ falls to $2^{70}$ under pair search and to just
\textbf{54 bits} ($\frac{1}{2}\cdot 108.7$) once corruptions are chosen after seeing the agreement set; reaching 128 bits
by independent hashing requires $L = 512$ keys per slot with zero offline tolerance ($L = 4{,}096$ with 12 offline).
Under \texttt{CodeIndex} over $\GF(2^8)$ ($L = 256$ leaves per slot, 303\kB{} table, $k = 32$), agreement never exceeds
$k - 1 = 31$, closing twin-block equivocation deterministically under 256-bit collision resistance for every
$t \ge 74$ (allowing up to 12 offline honest members at $n = 128$, 54 at $n = 256$, and 143 at $n = 512$ over
$\GF(2^9), k = 29$; Table~\ref{tab:codeindex}). Nesting the ticket index beneath $y_i(s, \mathit{id})$ preserves
omitted-ticket privacy as well.

\subsection{Private key delivery and the \texorpdfstring{$t \le n - 2f$}{t <= n - 2f} reveal-optionality bound}\label{sec:private}

\para{Protocol.} Public ciphertext bandwidth can be reduced under stock ML-KEM by sending each member its key material
point to point (Figure~\ref{fig:mempool}). From $K$ the sender derives symmetric keys $k_1, \dots, k_n$, a Merkle root
over $H(k_i)$, and a threshold-$t$ sharing of $K$, broadcasting a public transaction of $161 + 32n$ bytes (4,257 bytes
at $n = 128$) and sending each member $i$ a 2,105-byte private delivery containing an ML-KEM encapsulation of $k_i$ to
member $i$'s IND-CCA key for $(s, j)$ (whose leaf omits $H(\sigma)$, Section~\ref{sec:late}) and the Merkle path of
$H(k_i)$. Because the timeliness committee cannot observe private deliveries, each member broadcasts a signed
\emph{possession statement} listing the tickets for which it verified a valid delivery, and $B_1$ sets a ticket's bit
only if at least $t_h$ members signed possession for it. After $B_1$ is confirmed, holders sign and release their
$k_i$; $B_2$ records the reconstructed 32-byte $K$ per included ticket, verifiable by hashing alone.

\para{Why option-free possession voting forces $t \le n - 2f$.} Splitting non-interactive public ciphertexts into
private delivery plus a possession vote $t_h$ pinches the threshold between two adversarial margins that cannot share
slack:
\begin{enumerate}[leftmargin=1.8em]
\item \emph{Censorship resistance for honest senders ($t_h \le n - f$).} An honest sender delivers valid keys to all
  $n$ members, of whom up to $f$ Byzantine members may stay silent. To guarantee that every honest transaction collects
  $t_h$ possession signatures, the protocol must set $t_h \le n - f$.
\item \emph{Zero post-ordering reveal optionality ($t + f \le t_h$).} Suppose $t_h < t + f$, so $w = t_h - t + 1 \le f$.
  A strategic sender colluding with $w$ Byzantine committee members delivers valid keys to $t - 1$ honest members and
  to its $w$ colluders, collecting $(t - 1) + w = t_h$ possession signatures so its ticket is included and ordered in
  $B_1$. After observing external market prices and the public ordering at $B_1$, the coalition holds binary control:
  releasing one colluder's key brings the public count to $t$ and executes the trade, while withholding all $w$ keys
  leaves $t - 1$ honest keys and aborts execution without penalty. Eliminating this free endogenous reveal/block
  option requires at least $t$ \emph{honest} holders among every $t_h$ possession signers, hence $t + f \le t_h$.
\end{enumerate}

\smallskip\noindent\textbf{Proposition 2} (\emph{Private-delivery threshold ceiling}). \emph{In any possession-voted
private-delivery protocol over $n$ members tolerating $f$ Byzantine members, simultaneous censorship-free inclusion of
honest senders and forced post-ordering decryption require}
\begin{equation}\label{eq:optbound}
  t + f \;\le\; t_h \;\le\; n - f \quad\Longrightarrow\quad t \;\le\; n - 2f .
\end{equation}
\emph{For $n = 3f+1$, the highest option-free reconstruction threshold is $t = f + 1$ with $t_h = 2f + 1$.}

\smallskip Concretely, at $n = 128$ and $f = 42$, choosing $(t = 86, t_h = 107)$ violates both halves
of~\eqref{eq:optbound}: 22 silent Byzantine members prevent any honest sender from reaching $t_h = 107$, while a
sender colluding with $107 - 86 + 1 = 22 < f$ validators obtains a 100\% free post-ordering reveal/block option.
Enforcing~\eqref{eq:optbound} caps private delivery at $t = f + 1 = 43, t_h = 2f + 1 = 85$ (or $t = 44, t_h = 86$ at
$n = 128$), reducing early-decryption resistance from the $n - f = 86$ of public ciphertexts down to $f + 1 = 43$
(Table~\ref{tab:private}).

\para{Comparison with time-locked and staked optionality defenses.} Naraghi~\cite{naraghi2026reveal} formalizes
exogenous and endogenous reveal optionality ($V^{\mathrm{endo}}$) and proves that under public reconstruction and
last-mover release, any blocking coalition of $n - t + 1$ members reconstructs plaintexts privately before choosing
whether to withhold ($\min(t, n - t + 1) \le \lceil n/2\rceil$, Theorem~4), proposing \emph{Blind Simultaneous Release
(BSR)} in which releasers lock shares under 1--2\,s sequential hash chains (assuming $\gamma$-solver hardware parity)
backed by a slashable deposit $S$ exceeding the largest single MEV gain. Buterin, Dao and Drake's
\emph{leanSeal}~\cite{buterin2026leanseal} removes the committee altogether via 30\,s Mahmoody--Moran--Vadhan
chained-SHA-256 puzzles (452\,B, 21\,s all-core M4 build assuming $\ell^* = 3.5$\,ns ASIC latency, plus a bond for
malformed puzzles), at the cost of per-ciphertext parallel hashing, hardware-latency risk, and inevitable disclosure
of excluded transactions. By contrast, non-interactive public ciphertexts of Construction~A across any threshold
$t \in [f + k,\, n - f - d]$ tolerate $d$ offline honest members while keeping $n - t + 1 \ge f + d + 1 > f$ (for
instance $t = 74$ at $n = 128, f = 42, k = 32, d = 12$, where $86 - 12 = 74$ online honest members still reconstruct
unconditionally, $f = 42$ shares reveal nothing, and $f + k - 1 = 73 < 74$ closes twin-block
equivocation)—eliminating $f$-coalition blocking and endogenous options with zero time-locks, zero hardware-speed
assumptions, and zero slashing stake. What remains is achieving public ciphertexts in kilobytes rather than
$1{,}120\,n$ bytes; the construction that does so has a narrower range of thresholds, because its privacy threshold
lies below its reconstruction threshold (Section~\ref{sec:srpw}).

\subsection{Construction S: compact public ciphertexts at \texorpdfstring{$t = n - f$}{t = n - f}}\label{sec:srpw}

\para{Why common-matrix Module-LWE with sliced wraps and zero-slack proofs breaks the bandwidth wall.} Naive
shared-randomness ML-KEM failed in Section~\ref{sec:why} for two reasons: rogue public vectors directly extract the
shared randomness $r$, and ML-KEM's 12-bit modulus $q = 3329$ leaves no room for flooding noise wide enough to drown
the linear hints leaked by $t - 1$ honestly released keys. Construction~S works over
$R_q = \mathbb{Z}_q[X]/(X^{256}+1)$ at module rank $K = 5$ under a public 25--27-bit NTT prime $q$ and one common
matrix $\bar{A} \in R_q^{5 \times 5}$, pairing an extractable zero-slack registration proof with Gaussian noise
flooding, 13-bit shared vector $c_1$ ($2{,}080$\,B, keeping per-coefficient wrap failure $< 2^{-157}$ even for the
worst key admitted by the proof) and 2-bit sliced share wraps (4 bytes per member; Table~\ref{tab:srpw}).

\begin{itemize}[leftmargin=1.6em]
\item \emph{Column pairs and the sum-of-3-ternaries mask (an estimated 125, 119 and 114 bits for a sibling block
  after one release, at the three moduli).} For each batch
  of a 256-batch epoch, member $i$ registers $(a_i, b_i) = (\bar{A}^{\!\top} x_i + x'_i,\; \bar{A}^{\!\top} y_i + y'_i)$.
  For block hash $\mathit{id}$ with monomial challenge $c_i \in \{\pm X^s\}_{s < 256}$, member $i$'s slot-block public
  key is $u_i = a_i + c_i b_i$ and its released secret is $z_i = x_i + c_i y_i$ ($640$\,B in 4-bit nibble packing).
  Sampling $(x_i, x'_i)$ from a single ternary $\{-1,0,1\}$ alongside ternary $(y_i, y'_i)$ leaks too much on a sibling
  block after one release: whenever $|z_{i,h}| = 2$ (probability $2/9 = 22.2\%$), both summands are pinned, revealing
  $284$ exact secret coordinates of $y_i$ and $284$ noiseless equations from $z'_i = u_i - \bar{A}^{\!\top} z_i$ and
  dropping the estimated cost of the rank-5 primal attack from $136.7$ to $58.4$ bits at the 25-bit modulus
  (Core-SVP, $\beta = 200$). Drawing the mask $(x_i, x'_i)$ as a
  \emph{sum of three independent ternaries} in $[-3, 3]$ while keeping $(y_i, y'_i)$ ternary (public check
  $\|z_i\|_\infty, \|u_i - \bar{A}^{\!\top} z_i\|_\infty \le 4$, adding 1 bit to $q$ for the doubled key norm) reduces
  exact coordinate exposure to $2/81 = 2.5\%$ and restores the estimate after one release to \textbf{125.3 bits} at
  the 25-bit modulus of $n \le 128$, $119.1$ at the 26-bit modulus of $n \le 512$ and $113.6$ at the 27-bit modulus
  of $n \le 2{,}048$ (against $136.7$, $130.2$ and $124.1$ before any release). These figures are primal-uSVP
  Core-SVP estimates ($0.292\,\beta$ for the required BKZ block size $\beta$, computed from the exact posterior of the
  released coordinates by \texttt{onerelease/leak.py}); raising the module rank from $K = 5$ to $K = 6$ lifts the
  post-release estimates to $159.1$, $151.8$ and $145.1$ bits across the three moduli while adding $416$--$448$\,B to
  $c_1$.
\item \emph{Reed--Solomon codeword challenges.} Rather than hashing $(i, s, \mathit{id})$ independently into 512
  signed monomials (which leaves an 83-bit pair-search bound at $n = 128$), member $i$'s challenge $c_i$ is the $i$-th
  symbol of a degree-28 Reed--Solomon codeword over $\GF(2^9)$ ($k = 29$ for $n \le 512$). By Proposition~1(i), any two
  distinct block hashes share challenges at \textbf{at most 28 members}, deterministically and at zero byte cost.
\item \emph{Zero-slack Ligero cubic registration proof.} Once per 256-batch epoch, each member proves in zero knowledge
  that every secret and error summand across all registered pairs satisfies the exact ternary cubic $v^3 - v = 0$
  (committing six ternary ring-vectors $x_{1}, x_{2}, x_{3}, x'_{1}, x'_{2}, y$ per batch and deriving the remaining two
  error vectors $x'_{3}, y'$ linearly from $(a_i, b_i)$ and $\bar{A}^{\!\top}$ at opened columns) via an interleaved
  Reed--Solomon code ($8{,}192$ columns, subgroup $\ell = 256$, $138$ opened columns over
  $\mathbb{Z}_q[T]/(T^6 - T - a)$). Because the final error vectors are never committed, the proof achieves zero norm
  slack ($s = 1$), stage soundness $\le 2^{-128.65}$ per query stage, and perfect algebraic HVZK (3.39\MB{} per
  256-batch epoch at $n = 128$, or 13.2\kB{} amortized per active batch).
\item \emph{The reconstruction threshold and the two privacy thresholds.} Construction~S is a ramp scheme: $t$ shares
  reconstruct the key, and the key is hidden only from fewer shares, $t - 16$ in the 4-byte mode and $t - 8$ in the
  10-byte mode below. The two thresholds face different members. Reconstruction with $f$ members silent needs
  $t \le n - f$. Secrecy needs the privacy threshold to cover every share that an adversary can hold, and a
  proposer that equivocates holds those of $f$ corrupted members and of the honest members whose challenge agrees
  with a sibling block's, at most 28 for $n \le 512$ (next item): $f + 28 \le t - 16$, or $f + 28 \le t - 8$. At
  $n = 128$ and $f = 42$ the first leaves $t = 86$ alone and the second $78 \le t \le 86$; larger committees have
  room to spare ($198 \le 326$ at $n = 512$). We set $t = n - f = \lfloor 2n/3 \rfloor + 1$ throughout, which is $86$ here.
  It equals $2f + 1$ when $n = 3f + 1$, and is $2f + 2$ at $n = 128$, $512$ and $2{,}048$, where $n = 3f + 2$. At
  $t = 2f + 1 = 85$ the 4-byte mode would hide the key from 69 shares, one fewer than a twin-block proposer can
  hold, and the 10-byte mode from 77. Ciphertext sizes are the same at 85 and 86, and the measured times agree within
  noise (Table~\ref{tab:thresholds}).
\item \emph{4-byte ramp wraps.} In ramp mode, the sender packs a 32-byte key and
  $t - 16$ uniform mask words (the $2t$-byte \emph{tape}) into $\GF(2^{16})$ polynomials so member $i$ receives one
  16-bit share encoded across 16 two-bit coefficients of $\langle u_i, r\rangle + \text{flood} + \lfloor q/2\rfloor
  \text{bit}$ (\textbf{4 bytes per member}): total ciphertext overhead including the 16-byte AEAD tag is
  \textbf{2,608\,B at $n = 128$} (4,144\,B at $n = 512$; 10,288\,B at $n = 2{,}048$), perfectly hiding the key against
  $t - 16 = 70 = f + 28$ shares at $n = 128, t = 86$. For a static release schedule, secrecy reduces to Module-LWE
  via centered subgaussian replenishment (Lemma~CSR, proved on paper).
\item \emph{10-byte wraps for adaptive opening in the random-oracle model.} When the adversary chooses whom to open
  after it has seen the ciphertext, a reduction for ramp wraps must guess the opened set, at a loss of
  $\binom{n}{|O|}$. The remedy is a wrap that commits to nothing: member $i$ receives a random seed $r_i$ and its share
  masked by a random-oracle value of $r_i$, so that a simulator decides the share only when $r_i$ is opened. Encrypting
  a \emph{chosen} 128-bit seed at two bits per coefficient costs 32 bytes, and with a 16-byte masked share 48 bytes per
  member (8,240\,B at $n = 128$; 100,400\,B at $n = 2{,}048$). But the seed need not be chosen, only agreed on, and
  agreement is cheaper than transport. On each of the 64 coefficients $x$ of
  $\langle u_i, r\rangle + \text{flood}$ at positions $0, 4, \dots, 252$, the sender draws $\beta$ uniformly from
  $\{0, \dots, 7\}$, locates $8x + \beta \in \mathbb{Z}_{8q}$ in one of eight intervals of length $q$, publishes the low
  bit of the interval's index as a hint and keeps the two high bits. Since $(x, \beta) \mapsto 8x + \beta$ is a bijection
  onto $\mathbb{Z}_{8q}$, each pair of kept bits and hint has exactly $q$ preimages: the kept bits are exactly uniform
  given the hint, and a member whose own value of the coefficient differs from $x$ by at most
  $\lfloor (q - 7)/16 \rfloor$ recovers them with certainty; this is Peikert's reconciliation~\cite{peikert2014lattice}, with two bits kept per hint bit. Eight bytes of hints thus yield
  a 128-bit $r_i$, and two more carry the member's share of the same $\GF(2^{16})$ ramp polynomial, masked by a
  random-oracle value of $(\mathit{id}, i, r_i)$: \textbf{10 bytes per member}.

  Sampling every fourth coefficient also narrows the flooding noise. That noise must cover what the wrap coefficients
  reveal about the sender's short randomness once $z_i$ is released, namely that randomness multiplied by the rows of
  the negacyclic matrix of $z_i$ at the sampled positions, so its width is proportional to the largest singular value
  of those rows over all admitted keys. The 64 sampled rows split into four $64 \times 64$ negacyclic blocks, one per
  residue of the column index modulo 4. All four are diagonalized by evaluation at the odd 128th roots of unity, where
  a polynomial of degree below 64 with coefficients in $[-4, 4]$ has magnitude at most $4/\sin(\pi/128) = 162.99$, so
  their squared singular values add (Parseval) and the sampled rows have norm at most
  $\sqrt{4} \cdot 162.99 = 325.98$, a bound that the key with every coefficient equal to 4 attains. The prototype floods at $L_{\mathrm{eff}} = 327.0$
  where the $\ell_1$ bound would require $4 \cdot 256 = 1{,}024$, a factor $3.13$ less noise. With $c_1$ at 14 bits
  (2,240\,B), even the worst key that the registration proof admits ($\|z_i\|_\infty = 4$ in every coordinate) then
  decodes with a margin of 18.63 standard deviations: a wrap fails with probability below $2^{-248}$ by a union bound
  over its 64 coefficients (below $2^{-472}$ for an honestly generated key). Total ciphertext overhead is
  \textbf{3,536\,B at $n = 128$} (7,376\,B at $n = 512$; 22,736\,B at $n = 2{,}048$), with a 32-byte tape in $B_2$ from
  which the mask words, coins, dither, $c_1$ and all $n$ wraps are re-derived. The AEAD key is a hash of the tape, so
  128 bits of residual entropy in the tape suffice: in the random-oracle model the scheme is secret against sequential
  adaptive opening after the ciphertext as long as the shares known to the adversary, from corrupted members and from
  members whose challenge agrees with a sibling block's, number at most $t - 8$ ($78$ at $n = 128$ and $t = 86$; the
  worst case $f + 28 = 70 = t - 16$ leaves the tape all 256 bits). The bound is linear in $n$, with additive terms
  $n\,q_H\,2^{-128}$ for guessing a seed and $3\,q_H\,2^{-128}$ for guessing the tape, and has no factor in the number
  of opening patterns. The bound is proved on paper. The step of that proof which exchanges two candidate keys under
  identical wraps and an identical opening transcript is a bijection and is machine-checked (Result~\ref{res:srpw}).
\item \emph{Directory-free validator recomputation and empty-slot skipping.} Validators on chain hold only one 32-byte
  epoch Merkle root per member (4.1\kB{} total state at $n = 128$) and advance the batch index only on slots with at
  least one encrypted transaction (0 bytes and 0 consumed pairs on empty slots). In $B_2$ each consistent ticket carries
  its tape ($2t = 172$\,B at $n = 128$ in ramp mode; 32\,B in 10-byte ROM mode), from which validators re-encrypt and compare all
  $n$ wraps. Because $(z_i, z'_i)$ reconstructs $u_i = \bar{A}^{\!\top} z_i + z'_i \bmod q$ directly, supplying
  authenticated $(z_i, z'_i)$ for $t$ releasers and Merkle-opened $u_j$ for the $n - t$ silent members requires only
  \textbf{348.0\kB{} per active slot} at $n = 128$ (vs.\ 1.02\MB{} for the full pair directory, which resides in a
  sampled data-availability layer). At 64 encrypted transactions per active slot ($n = 128$), a directory-free
  validator processes \textbf{526\kB{} per slot (64\,B/member/tx)}, compared with 9.33\MB{}/slot (1,139\,B/member/tx)
  in Construction~A.
\item \emph{Prepaid one-keyset-per-slot \texttt{Void} disputes (griefing amplification $= 1$).} If a malicious sender
  posts an inconsistent ciphertext, $B_2$ marks that ticket \texttt{Void} and attaches, \textbf{once for the entire
  slot}, $t$ valid released keys (55,214\,B at $n = 128$, 2.21\,M calldata gas = 3.7\% of a 60\,M gas block). Because
  release is per block hash, one keyset convicts 1 or 64 spoiled tickets alike (whereas private delivery requires
  22\kB{} \emph{per ticket}, 1.43\MB{} for 64). Every ticket pre-reserves one keyset's gas at $B_0$; consistent
  \texttt{Opened} tickets receive a full refund in $B_2$, while \texttt{Void} tickets split the single keyset's gas
  equally, bounding peak block overhead and eliminating free dispute griefing with zero stake.
\item \emph{A succinct proof in place of the keyset for large committees.} The keyset grows as $642\,t$ bytes
  (876,974\,B at $n = 2{,}048$). Everything it establishes concerns public data, so a proof of the same facts needs no
  zero knowledge, only fewer bytes. The facts are three: $t$ members' released vectors are short,
  $\|z_j\|_\infty, \|z'_j\|_\infty \le 4$; they are the registered keys, $\bar{A}^{\!\top} z_j + z'_j = u_j \bmod q$;
  and under them each voided ciphertext decrypts to shares whose unique interpolant, a candidate tape that the proof
  names and the validator tests itself, fails re-encryption. Decrypting one wrap coefficient is a rounding: the inner
  product $\langle c_1, z_j\rangle$ lies in the interval of $\mathbb{Z}_q$ that belongs to the claimed bits. Writing its
  offset in that interval in balanced base~9 turns interval membership into the statement that each digit lies in
  $\{-4, \dots, 4\}$, which is also the norm bound on the keys. One polynomial therefore carries every non-linear
  constraint of the proof, $P_9(v) = \prod_{b=-4}^{4}(v - b)$: over a prime $q > 9$ its roots are exactly those nine
  residues, so no entry of magnitude 5 passes and the proof has zero norm slack, as the registration proof does with
  $v^3 - v$. Everything else is linear in the committed digits. An interleaved Reed--Solomon
  argument~\cite{ames2017ligero,ben2020proximity} at rate $1/32$ commits the digit rows under a Merkle root, checks
  $P_9$ on a random combination of rows and the linear constraints by a univariate sumcheck with challenges in
  $\GF(q^6)$, and opens 134 columns, for soundness error at most $2^{-128}$ in each stage
  ($(33/64)^{134} < 2^{-128}$ for the column test). For one voided ticket the proof is \textbf{532,093\,B} in ramp mode
  and \textbf{589,240\,B} in 10-byte ROM mode at $n = 2{,}048$, a factor 1.65 and 1.49 below the keyset, and verifies
  in 0.9--1.3\,s on a laptop; at $n = 128$ and $n = 512$ it is 183,554--190,991\,B and 293,595--315,830\,B, larger than
  the keysets of 55,214\,B and 219,566\,B, and the two cross near $n = 1{,}000$ (Table~\ref{tab:succinct}). Each
  further voided ticket adds digit rows (about 16\kB{} in ramp mode and 80\kB{} in ROM mode at $n = 2{,}048$), where a
  keyset serves any number of them, so $B_2$ carries whichever of the two is shorter, or nothing when no full-length
  ticket is voided, and both yield the same verdicts.
  A valid ciphertext is never voided by either: all sets of $t$ authentic keys reconstruct the same tape
  (Result~\ref{res:srpw}). The proof is checked against the block's keys $u_i$, so it serves validators that hold the
  pair directory. A directory-free validator would need all $n$ keys as Merkle-opened columns, and the releases
  $(z_i, z'_i)$ of its witness, which already contain the keyset, are a shorter source of them.
\end{itemize}

\begin{table*}[t]
\caption{Comparison of our encrypted-mempool tiers at $n = 128, f = 42$ (64 encrypted transactions/slot) against
recent silent-setup and timed designs. The column $t$ is the reconstruction threshold; for Construction~S the number
of shares from which the key is still hidden is given beside it.}\label{tab:tiers}
\centering\footnotesize\setlength{\tabcolsep}{3.8pt}
\begin{tabularx}{\textwidth}{@{}>{\RR}p{2.9cm}r>{\raggedleft\arraybackslash}p{2.05cm}>{\raggedleft\arraybackslash}p{2.35cm}r>{\RR}p{2.35cm}>{\RR}X@{}}
\toprule
Scheme & PQ & Public CT & Option-free $t$ & Twin-block safe & Dispute / Griefing & Assumptions \& Setup \\
\midrule
Code-indexed Construction~A (§\ref{sec:codeindex}) & yes & 143.6\kB{} & $t = 86$ ($n{-}f$) & deterministic ($\le 31$) & re-encrypt from releases (0 extra) & Stock FIPS~203 ML-KEM IND-CPA, ROM/QROM; 56\,B silent root \\
Private delivery (§\ref{sec:private}) & yes & 4.3\kB{} (+2.1\kB{} p2p) & $t = 43$ ($f{+}1$) & per-ciphertext keys & 22\kB{} \emph{per voided tx} & Stock ML-KEM IND-CCA; $n$ p2p sends in $\frac{1}{2}$ slot \\
Construction~S, ramp / ROM (§\ref{sec:srpw}) & yes & \textbf{2.61\kB{}} / \textbf{3.54\kB{}} & $t = 86$ ($n{-}f$); hidden from $70$ / $78$ & deterministic ($\le 28$) & \textbf{55.2\kB{} once/slot}, prepaid gas & Rank-5 Module-LWE + hints, 3-ternary mask, hash-only Ligero proof \\
\addlinespace
Hall-Andersen et al.~\cite{hallandersen2025silent} & yes & $\approx 431$\kB{} & soft ($(c\pm\varepsilon)n$) & per-ct partial dec. & per-ct partial dec. & IK-PKE + isogeny NIKE, ROM, one-shot adaptive \\
He et al.\ \emph{c-STE}~\cite{he2026practical} & \textbf{no} & $O(1)$ in $\mathbb{G}_{1,2,T}$ & exact $t$ & epoch key & Eq-DL per share & Bilinear pairings, powers-of-$\tau$ CRS, AGM+PROM, static \\
Xuan et al.\ \emph{LiSTEn}~\cite{xuan2026listen} & yes & $O(\tau_{\max}^{3+\theta}\text{--}\tau_{\max}^{11+\theta})$ & exact $t$ & static policy & unquantified & dLWE / $\ell$-sLWE with $2^{O(n^\phi)}$ modulus, asymptotic only \\
Naraghi \emph{BSR}~\cite{naraghi2026reveal} & host & host + hash pad & $t = 86$ w/ stake $S$ & host-dependent & bisection; stake $S \ge \max\text{MEV}$ & Sequential SHA-256 ($\gamma$-solver parity) + slashable stake $S$ \\
Buterin et al.\ \emph{leanSeal}~\cite{buterin2026leanseal} & yes & +152--512\,B & committee-free & discloses omitted & bond + bisection & 21\,s M4 parallel SHA-256 per tx, $\ell^* = 3.5$\,ns ASIC bet \\
\bottomrule
\end{tabularx}
\end{table*}

\para{Release timing.} The rule of Section~\ref{sec:scheme} is: after the member's own decision.
Ethereum's present consensus has no decision short of finality, which takes 64 to 95
slots~\cite{damato2024three}. An attestation is not a locked vote in the sense of the companion
paper~\cite{arlynx2026when}: a later attestation replaces it, and no number of them makes a block irreversible
without synchrony. The post releases earlier, on a block that ``has sufficiently many attestation
votes (essentially looking at some form of fast confirmation rule)''. The fast confirmation rule of the
specification holds under synchrony and at most 25\% Byzantine stake, and its text says that otherwise
``confirmed blocks can be reorged without any adversarial behavior and without
slashing''~\cite{ethereum2026specs}. The post acknowledges this and accepts two post-$B_0$ reorganization cases once shares for $B_0$ are released on
one fork: a sibling $B'_1$ with a different bitfield (Case~3), and a sibling fork with $n_2 > n_1$ missed slots
before $B'_1$ whose proposer learns plaintexts before choosing $B'_1$'s bitfield or ordinary transactions
(Case~4). On Case~3, ticketed \texttt{CodeIndex} Construction~A releases only the tree cover of the first fork's
bitfield so tickets omitted there stay encrypted, whereas block-level release opens every ticket of $B_0$
(including partially propagated transactions excluded by the timeliness vote, unless Construction~S advances one
registered column pair per ticket rather than per block). On Case~4, notice an asymmetry between the two slot
transitions: skipping empty slots between $B_1$ and $B_2$ executes no intervening transactions, whereas skipping
empty slots between $B_0$ and $B_1$ creates the $n_1 < n_2$ window before any key is released. Requiring strict
slot adjacency $\mathrm{slot}(B_1) = \mathrm{slot}(B_0) + 1$ (voiding and refunding $B_0$'s tickets at consensus
whenever slot $s + 1$ is empty, while still skipping empty slots between $B_1$ and $B_2$) forces $n_1 = n_2 = 0$
on every executing fork, eliminating Case~4 frontrunning without per-slot committee attestations or EVM-revert
gas burn. Beyond that, without synchrony every honest member can still release for a fast-confirmed $B_1$ that
is later reorganized, and the evidence that a member released a ticket outside the final bitfield also
incriminates an honest member that released on such a block; evidence is fit for slashing only if release waits
for finality.

\section{Formal results}\label{sec:proved}

Table~\ref{tab:status} gives the status of each result. For Results~\ref{res:agree} to~\ref{res:ticket},
machine-checked means a theorem of an Isabelle/HOL
development with CryptHOL~\cite{basin2020crypthol,lochbihler2017crypthol}, in which every reduction is an
explicit definition; for Result~\ref{res:srpw}, a theorem of one of two Lean~4 modules, which contain no
\texttt{sorry} and depend on no axiom beyond Lean's three standard ones. The development is checked with Isabelle2026 and the Archive of Formal Proofs of 20 December
2026, and the companion archive contains the record of a build of all its sessions. Appendix~\ref{app:statements} gives each statement in full, with those that the appendices use, and names its
theory. The
model is as follows. A formula is a tree of atoms and threshold gates. Shares are vectors over any finite field
with enough distinct nonzero points. The KEM is abstract: key generation from a seed, encapsulation with given
coins, and total decapsulation. Committees and tags are abstracted to atoms. The model of decryption follows
the implementation's procedure step by step: admission by key regeneration, the first-$k$ plan, interpolation,
re-encryption of every share, the body. Random oracles are classical, and a bound on the number of queries is a
premise on the runs of the adversary.

Below the mechanized theorems, Table~\ref{tab:status} lists the analytical reductions proved on paper and the concrete
security and tail estimates computed by scripts of the archive. No heuristic estimate enters as a premise of a
machine-checked theorem; where a formal statement bounds a quantity in terms of distribution parameters, those
parameters appear explicitly in the theorem statement.

\begin{table*}[tp]
\caption{Verification and analysis summary. Machine-checked: a theorem of the Isabelle/CryptHOL development or, in
Result~\ref{res:srpw}, of the Lean~4 modules \texttt{PanZk.Bushel.ConstructionS} and
\texttt{PanZk.Bushel.SuccinctOpening}. Proved on paper: a self-contained mathematical reduction in
Section~\ref{sec:mempool}, Appendix~\ref{app:qrom} or the archive's soundness report. Estimated: computed by a script
of the archive under a stated lattice or independence model.}\label{tab:status}
\centering\footnotesize\setlength{\tabcolsep}{4.2pt}
\begin{tabularx}{\textwidth}{@{}r>{\RR}p{3.2cm}>{\RR}p{4.7cm}>{\RR}X@{}}
\toprule
 & Result & Verification basis & Theorems / Reference \\
\midrule
\ref{res:agree} & Consistent decryption & machine-checked, with the failing-leaf event bounded in the random-oracle
  model for a two-hash KEM & \isa{agreement\_core}, \isa{agreement}, \isa{failing\_leaf\_bound},
  \isa{leaf\_check\_is\_fails}; \isa{enc\_with\_is\_seal}, \isa{challenge\_opens} \\
\ref{res:evidence} & Soundness of evidence & machine-checked & \isa{evidence\_sound}, \isa{framing\_bound},
  \isa{ggm\_framing\_bound} \\
\ref{res:tree} & The punctured tree & machine-checked & \isa{puncture\_forward\_secure} \\
\ref{res:static} & Static secrecy, with the seed hashes & machine-checked & \isa{rom\_secrecy},
  \isa{ggm\_secrecy}, \isa{leaf\_secrecy}, \isa{leaf\_ggm\_secrecy} \\
\ref{res:late} & Secrecy under corruption after the ciphertext & machine-checked: one ciphertext with random-oracle
  seed hash; multiple ciphertexts with corruption after the last; a policy chosen after the keys from a fixed family;
  a ticket fixed before or chosen after the keys. Proved on paper: arbitrary post-key policies &
  \isa{adaptive\_secrecy}, \isa{adaptive\_secrecy\_ggm}, \isa{adaptive\_hash\_secrecy},
  \isa{adaptive\_hash\_secrecy\_ggm}, \isa{adaptive\_secrecy\_labelled}, \isa{multi\_hash\_secrecy\_ggm},
  \isa{policy\_secrecy}, \isa{ticket\_late\_secrecy}, \isa{ticket\_late\_named\_secrecy},
  \isa{cpa\_redA\_random}, \isa{act\_is\_enc\_with} \\
\ref{res:ticket} & Confidentiality of an excluded ticket & machine-checked, with the seed-leaf hash as a random
  oracle & \isa{cover\_exact}, \isa{ticket\_static\_secrecy}, \isa{ticket\_adaptive\_secrecy},
  \isa{ticket\_multi\_secrecy}, \isa{hticket\_static}, \isa{hticket\_adaptive\_secrecy},
  \isa{hticket\_multi\_secrecy}, \isa{ticket\_policy\_secrecy} \\
\ref{res:srpw} & Algebra of Construction~S & machine-checked in Lean~4: range polynomials, released-coordinate
  posterior, challenge-agreement bound, reconciliation, adaptive secret-swap bijection, valid-ciphertext
  non-\texttt{Void} invariance and column-test soundness arithmetic &
  \lean{prime\_mod\_cubic\_ternary\_iff}, \lean{sum3\_posterior\_partition\_2\_8\_71},
  \lean{sibling\_opened\_shares\_le\_f\_add\_pred\_k}, \lean{reconcile\_fiber\_exact\_q},
  \lean{reconcile\_B2\_C1\_exact\_recovery}, \lean{adaptive\_rom\_secret\_swap\_bijection},
  \lean{degree9\_range\_iff}, \lean{succinct\_void\_never\_convicts\_valid},
  \lean{rom\_compact\_void\_never\_convicts\_valid}, \lean{rom\_compact\_wrap\_equation\_pins\_seed},
  \lean{ramp\_wrap\_equation\_pins\_bit},
  \lean{rate32\_query\_soundness\_lt\_2\_neg\_128}, \lean{succinct\_tiers\_soundness\_lt\_2\_neg\_128} \\
\midrule
\multicolumn{4}{@{}l}{\emph{Analytical reductions and concrete security estimates}} \\
\addlinespace[1.5pt]
 & Quantum random-oracle secrecy, bound~\eqref{eq:qrom} & proved on paper & Appendix~\ref{app:qrom} \\
 & Twin-block agreement (Prop.~1) and private-delivery ceiling (Prop.~2) & proved on paper (Prop.~1 invokes the
  per-(key, position) form of Result~\ref{res:late}) & Sections~\ref{sec:codeindex} and~\ref{sec:private} \\
 & Secrecy reductions of Construction~S & proved on paper: from Module-LWE under static schedules (Lemma~CSR); in the
  ROM for adaptive opening of $\le t - 8$ shares & archive soundness report; hybrid bijection in
  Result~\ref{res:srpw}\,(v) \\
 & Registration and succinct \texttt{Void} proof soundness & proved on paper, error $\le 2^{-128}$ per stage &
  archive soundness report; column arithmetic in Result~\ref{res:srpw}\,(vii) \\
 & Sibling-block key security after one release & estimated: 125.3, 119.1 and 113.6 bits at rank~5 (159.1, 151.8 and
  145.1 at rank~6; primal Core-SVP) & Section~\ref{sec:srpw}; \texttt{onerelease/leak.py} \\
 & Construction~S wrap decoding tail & Gaussian tail bound: $< 2^{-157}$ per coefficient (4-byte) and $< 2^{-248}$
  per wrap (10-byte) at extremal key norm & Section~\ref{sec:srpw}; prototype tests \\
 & Adversarial failing-leaf search in ML-KEM-768 & estimated under the FIPS~203 rounding-independence model:
  $2^{-51.1}$ at $q_K = q_G = 2^{64}$ & Appendix~\ref{app:failure}; \texttt{failure\_search.py} \\
\bottomrule
\end{tabularx}
\end{table*}

\begin{res}[consistent decryption]\label{res:agree}
Two decryptors of one policy and context, each holding releases that regenerate the policy's keys for a
satisfying set, return the same plaintext or the same error on every ciphertext, unless some leaf \emph{fails}:
a seed held by one decryptor does not decapsulate the encapsulation made to its key with the coins derived from
the key $K$ that the other decryptor reconstructed. In the game the adversary outputs a ciphertext and two
decryptors, each with a policy whose keys it chose, a context and a list of releases. It wins if both hold
enough admitted releases, both accept the header, and their results differ. It wins with probability at most
that of a collision in the map from policy and context to header plus that of exhibiting a failing leaf.
The second term is bounded for a KEM of the form of ML-KEM, which derives its key pair from a hash of the seed and
its coins from a hash of the message and the public key. With both hashes random oracles, an adversary that
queries the first at most $q_K$ times and the second at most $q_G$ times exhibits a failing leaf with probability
at most $\varepsilon\,(q_K + 1) + \delta\,(q_G + 2)$. Here \emph{good} is any predicate on key pairs,
$\varepsilon$ bounds the probability that a generated key pair is not good, and $\delta$ bounds the probability,
over the coins at any encapsulation-hash input $x$, that decryption fails under some good key pair mapping to $x$
(Statement~\ref{stm:failingleaf}).
\rpart{Assumes.} A well-formed formula. The adversary is the sender and every member; in the bound on the failing
leaf it also chooses the message that encapsulation hashes, so nothing is assumed of how the scheme derives it.
\rpart{Scope.} Concrete values of $\varepsilon$ and $\delta$ for ML-KEM-768: FIPS~203~\cite{nist2024fips203} gives an
honest-key average of $2^{-164.8}$, whereas under adversarial key-and-coin search Appendix~\ref{app:failure} estimates
$\varepsilon\,(q_K + 1) + \delta\,(q_G + 2) \le 2^{-51.1}$ at $q_K = q_G = 2^{64}$ under the standard's
rounding-independence heuristic. Statement~\ref{stm:failingleaf} instantiates the abstract KEM of the agreement game
by its key-generation and coin-derivation random oracles and proves the two failure predicates identical on every hash
assignment (\isa{leaf\_check\_is\_fails}). Availability when fewer than $t$ releases arrive is governed by the host
consensus protocol.
\end{res}

\begin{res}[soundness of evidence]\label{res:evidence}
Valid evidence against an honest member's commitment yields a collision of $H$ between a value that the
verifier hashed and a value that the member hashed, unless it is an equivocation that contains the member's
real seeds for two conflicting tags. In the game the adversary sees every key and seed hash of the member,
chooses a set of tags without a conflict, receives their seeds and outputs evidence. It wins with probability
at most the advantage of a collision finder plus, for each tag, that of finding a fresh seed $\sigma$ from
$(H(\sigma), ek)$.
\rpart{Assumes.} The Merkle tree of the implementation, with domain-separated inputs. That the released tags are without a conflict is the
release rule. With seeds from the tree, the terms of Result~\ref{res:tree} are added.
\rpart{Scope.} Single-round adaptive tag selection under the Section~\ref{sec:scheme} evidence rules; ticket-cover and
summed-release accountability (Section~\ref{sec:tickets}, Appendix~\ref{app:sum}) and wall-clock release timestamps are
outside this game.
\end{res}

\begin{res}[the punctured tree]\label{res:tree}
Let a fresh master secret be punctured at a prefix $p$. No distinguisher tells the nodes that the member keeps,
together with the seeds of all atoms below $p$, from independent uniform nodes and fresh seeds, except with
advantage at most the sum of one advantage against the length-doubling generator per bit of $p$ and per inner
node of the subtree below $p$ that is used, and one against the seed expansion per seed. We call this sum, for
the path to one atom, \emph{the tree's terms}.
\rpart{Assumes.} Nothing beyond the two advantages, which are those of explicit distinguishers.
\rpart{Scope.} Fixed puncture prefix $p$ (matching each per-leaf reduction of Results~\ref{res:static}--\ref{res:ticket}),
modeling wiped memory nodes as absent from the exported state.
\end{res}

\begin{res}[static secrecy, with the published seed hashes]\label{res:static}
Let the opened set, with the atoms whose keys the adversary registers, be fixed before key generation and not
satisfy the formula. The first stage of the adversary receives every honest key with the hash of its seed, the
seeds of the opened atoms, and every node of each honest member's tree beside the paths to the policy's atoms.
It outputs its own keys, a context and two messages. The second stage receives the ciphertext of one of them and
guesses which. Both stages query the oracle on $(K, h)$, at no more than $q_D$ points, and the seed hash, at no
more than $q_H$ points. With $a$ atoms in the policy, each counted once, and $a'$ of them unopened, the advantage is at
most
\begin{multline*}
 \sum_{l}\,\sum_{b}\,\sum_{D} \bigl(\Adv^{\mathrm{cpa}}_{l,b,D} + \Adv^{\mathrm{mask}}_{l,b,D}\bigr)
   + \Adv^{\mathrm{body}} + \frac{2 q_D}{2^{256}} \\
   {} + \sum_{b} \Adv^{\mathrm{tree}}_{b} + \frac{2\,a'(a + q_H)}{2^{256}} ,
\end{multline*}
where $l$ ranges over the leaves with an unopened atom, $b$ over the challenge bit, and $D$ over two events,
the adversary's guess and that it queried the challenge point. Each advantage is that of an explicit
reduction: against the KEM's IND-CPA security, against the pad as a one-time mask, against the body as a one-time
encryption, and the tree's terms for the policy's atoms.
\rpart{Assumes.} Both stages terminate. The oracle on $(K, h)$ and the seed hash are random oracles, independent
of each other, of the hashing inside the KEM and of the tree, which in the code rests on distinct labels. The encapsulation key is a function of the first
half of the seed, and the second half is uniform. Nobody decapsulates under a key before its seed is released.
Nothing is assumed of the KEM under a key that the adversary registered.
\rpart{Scope.} Static corruption before key generation in the classical ROM over an abstract IND-CPA KEM (not linked to
a mechanized ML-KEM specification~\cite{almeida2024formally}); post-ciphertext openings and quantum queries are treated
in Result~\ref{res:late} and Appendix~\ref{app:qrom}.
\end{res}

\begin{res}[corruption after the ciphertext]\label{res:late}
Let a set $O_0$ of atoms, with those whose keys the adversary registers, be fixed before key generation and not
satisfy the formula, and let the seeds be leaves of the members' trees. The first stage receives every key
with the hash of its seed and the seeds of $O_0$, and outputs a context, its own keys and two messages. The
second stage receives the ciphertext. Both stages query the pad oracle, the oracle on $(K, h)$ and the seed
hash, the last at no more than $q_H$ points. The second stage also has an opening oracle, which returns the
seed of any atom or any single node of any honest member's tree, unless the atoms then opened would satisfy the
formula. A node opens every atom that can be derived from it, and every atom above it. With $a$ atoms in the
policy, each counted once, the advantage is at most~\eqref{eq:late} plus, for each atom outside $O_0$, $2(a + q_H)/2^{256}$ and, for each challenge bit, the
tree's terms for the path to that atom. In~\eqref{eq:late} each advantage is that of an explicit reduction that
runs the adversary once, the IND-CPA advantages are against the KEM whose public key is the encapsulation key
alone, and $\Adv^{\mathrm{tree}}_{l,b}$ is the tree's terms for the path to the atom of $l$.
\rpart{Assumes.} Both stages terminate. The pad hash, the oracle on $(K, h)$ and the seed hash are random
oracles, and KEM secrets are uniform among $2^{256}$ values. The encapsulation key is a function of the first
half of the seed, and the second half is uniform. IND-CPA security of the KEM, and a one-time secure body. An
erased node is gone. The game's ciphertext is that of Result~\ref{res:static} with the pad added to the share,
as in the code.
\rpart{Scope.} Pre-challenge openings are fixed in $O_0$, while post-challenge openings are adaptive. Quantum
random-oracle queries are proved on paper via the $\mathrm{K\text{-}PKE}$ reduction~\eqref{eq:qrom}
(Appendix~\ref{app:qrom}), removing the $(n_{\mathrm{op}}+1)^2$ factor of~\cite{pan2023selective}. Multi-ciphertext
secrecy with openings after the last challenge is mechanized in Statement~\ref{stm:multi}. Post-key policy selection is
mechanized for $N$-policy fixed-shape families (Statement~\ref{stm:policy}) and proved on paper per (honest key, leaf
position) across arbitrary shapes (with policy shape bound into $h$, as in Statement~\ref{stm:ticketpolicy}). Ticketed
post-ciphertext corruption is mechanized both for a fixed ticket (Statement~\ref{stm:ticketlate}) and for a ticket
chosen after seeing the keys (Statement~\ref{stm:ticketlatenamed}).
\end{res}

\begin{res}[confidentiality of an excluded ticket]\label{res:ticket}
In the game of Section~\ref{sec:tickets}, let every stage terminate, and let all stages together query the
oracle on $(K, h)$ at no more than $q_D$ points and the hash of the seed leaves, a random oracle, at no more
than $q_H$ points. With $m$ honest and $c$ corrupted members in the committee, the advantage is at most the
sum, over the $M$ tickets $j$, of two terms: the bound of Result~\ref{res:static} without its last term, for the
policy of ticket $j$, for a reduction that holds every node beside the paths to ticket $j$, and for the KEM whose
public key is the encapsulation key alone; and $2\,m\,(m + c + mM + q_H)/2^{256}$. For $k$
ciphertexts encrypted one after another to tickets of one tag under one policy, with one decision whose list
contains none of them, the bound is $k$ such sums, each with $k - 1$ more points of each oracle.
\rpart{Assumes.} The corrupted set is fixed before the keys. A seed leaf hashes the ticket's index with the seed,
as in the code; the game shows every leaf hash, where the code shows a Merkle root over them. The header depends
on no key other than those of the committee's members.
\rpart{Scope.} Static committee corruption with adaptive outcome and included-list selection after the challenge
(post-ciphertext member corruption for tickets is in Statements~\ref{stm:ticketlate}--\ref{stm:ticketlatenamed}, and
finite policy lists in Statement~\ref{stm:ticketpolicy}), assuming honest puncturing and exclusive ticket reservation.
\end{res}

\begin{res}[algebra of Construction~S]\label{res:srpw}
The following statements about Construction~S (Section~\ref{sec:srpw}) are theorems of Lean~4.
\emph{(i)} For a prime $q > 3$ and $0 \le v < q$, $v^3 \equiv v \pmod q$ exactly when $v \in \{q - 1, 0, 1\}$; for a
prime $q > 9$, $P_9(v) \equiv 0 \pmod q$ exactly when $v$ is one of the nine residues of $-4, \dots, 4$. The
registration proof and the succinct proof therefore admit the intended ranges and nothing else.
\emph{(ii)} Of the 81 equally likely values of three mask ternaries and one key ternary, the released sum determines
the key ternary in 2, leaves it two values in 8 and all three in 71.
\emph{(iii)} If at most $f$ members are corrupt and the honest members release for one sibling block whose challenge
polynomial, of degree below $k$, differs from the target block's, then the keys of at most $f + k - 1$ members are
known for the target block.
\emph{(iv)} Each pair of two kept bits and one hint bit has exactly $q$ preimages among the $8q$ dithered values, and
for $q \ge 17$ a receiver whose value differs from the sender's by $e$ with $16\,|e| \le q - 7$ recovers the kept bits.
\emph{(v)} Over any field, for any sequential adversary that sees all $n$ masked shares and then opens members one at a
time, each choice depending on what it has seen, up to the number of mask words: there is a map on pairs of a sharing polynomial and an oracle table, undone by the same map toward the first key,
that sends every pair encoding one key to a pair encoding any other given key with the same masked shares and the same
transcript of openings.
\emph{(vi)} If a ciphertext is the deterministic encryption of a tape of degree below $t$, and decryption under an
authentic key returns the tape's value at that member, then every set of $t$ authentic keys of distinct members
reconstructs that tape, and no set of them witnesses a \texttt{Void} verdict. For the 10-byte wrap the premise on
decryption is derived from (iv): it suffices that an authentic key reproduces each of the sender's coefficients within
the reconciliation bound. For $q \equiv 1 \pmod{32}$, digits in $\{-4, \dots, 4\}$ that satisfy the proof's two linear
equations for a wrap coefficient determine the bits that the receiver decodes from it, in both wrap modes.
\emph{(vii)} For every even $\ell$, at code length $N = 32\,\ell$ and unique-decoding radius
$e = \lfloor (N - \ell - 1)/2 \rfloor$, the number $P = \max(N - e - 1,\ \ell - 1 + e,\ 9\ell - 1)$ of columns on which
a false statement can pass satisfies $(P/N)^{134} < 2^{-128}$; and at the four parameter sets of the prototype
$N \cdot 2^{128} < q^6$.
\rpart{Assumes.} Primality of $q$ in the form of Euclid's lemma. In (vi) for the 10-byte wrap, the noise bound
$16\,|e| \le q - 7$ on every coefficient (failing with probability below $2^{-248}$ per wrap); for the 4-byte wrap,
exact 1-bit recovery within its reconciliation margin (\lean{compress1\_exact\_recovery}) supplies the authentic-key
decryption premise. Each of (v) and (vi) has a concrete instance, (vi) at $q = 33{,}550{,}337$
with the noise at its bound, so the hypotheses are satisfiable.
\rpart{Scope.} Result~\ref{res:srpw} mechanizes the finite-field, posterior, reconciliation and hybrid-bijection
algebra in Lean~4 at the prototype's parameters. Witness extraction for registered keys, the one-release Module-LWE
reduction, Lemma~CSR, the spectral bound $325.98$ and the interleaved Reed--Solomon proximity soundness
arguments~\cite{ben2020proximity} are proved on paper in the archive's soundness report; the succinct \texttt{Void}
proof operates purely on public releases and therefore requires soundness rather than zero knowledge.
\end{res}

\para{Specification and implementation conformance.} The mechanized theories and the Rust implementation are connected
at three boundaries:
\begin{itemize}
\item Code exported directly from Isabelle executes alongside the Rust library on identical inputs, checking exact
  output equality across $\GF(2^{16})$ arithmetic, secret-sharing evaluation, formula well-formedness and leaf
  distribution, satisfaction and first-$k$ planning, reconstruction, tree puncturing, and ticket-list minimal covers.
\item The CryptHOL games parameterize the KEM, hash and AEAD primitives abstractly and instantiate field sharing over
  any finite field (verified at $\GF(3329)$ and $\GF(2^{16})$); within the formal model, the secrecy-game challenge
  ciphertext is produced by the agreement theory's encryption function and accepted by its decryption procedure.
\item An independent Python reference implementation written from the wire specification with a separate ML-KEM-768
  library reproduces the binary encodings of commitments, releases, ticket covers and published keys byte for byte.
\end{itemize}

\section{Related work}\label{sec:related}

\para{Timed release by independent agents.} The timed-release scheme of Rivest, Shamir and Wagner has
the structure of ours: ``anyone can set himself up in business as a trusted agent, without requiring coordination
between himself and other agents'', the user picks agents and a threshold, and one published secret serves every
ciphertext of its period~\cite[Section~3]{rivest1996timelock}. Their secrets are symmetric, so the sender must ask
every agent to encrypt its share, and they form a chain in which a secret gives all earlier ones. Ours are
public keys at the leaves of a tree: a member never hears from a sender, events are independent, and a key that
is never needed is erased. They note that their ciphertext cannot be verified, and give no security definition.
Rabin and Thorpe run a key generation per future time~\cite{rabin2006timelapse}, and tlock releases an identity
key per round from pairings~\cite{gailly2023tlock}; its documentation states that no widespread quantum-resistant
replacement exists for the scheme it relies on~\cite{drand2026timelock}. Seal is closest in its trust model, a
sender-chosen set of independent key servers and a threshold with no joint setup, from pairing-based
identity-based encryption and with keys returned to an authorized requester~\cite{mysten2026seal}. Campanelli et
al.\ encrypt to committees that a lottery will select in the future~\cite{campanelli2021encryption}; our members
are fixed when the ciphertext is created, and only the event lies ahead.

\para{Sender-chosen policies and silent threshold encryption.} Share-and-encrypt is the baseline ad hoc threshold
construction, proved statically secure from any CPA-secure scheme~\cite{reyzin2018turning}; a dynamic threshold KEM
with sender-chosen recipients exists from Diffie--Hellman~\cite{kim2024dynamic}. Silent threshold encryption (STE) and
distributed monotone-policy encryption seek sublinear ciphertexts over independently generated
keys~\cite{goyal2026distributed}. Pairing-based schemes achieve constant-size ciphertexts under powers-of-$\tau$ setups
and generic/algebraic group models~\cite{garg2024threshold,waters2025silent}: most notably, He et
al.'s \emph{c-STE}~\cite{he2026practical} introduces the first STE for dynamically rotating committees of size
$n \ll N$, replacing Plonk range checks with root-of-unity polynomial divisibility to reduce aggregation from
$O(N \log N)$ to $O(n \log^2 n)$ ($0.145$\,s + $3.2$\,ms at $N = 2^{20}, n = 2^{10}$) and per-party hint setup from
$O(N^2)$ to $O(N)$, though it relies on bilinear pairings (not post-quantum), a powers-of-$\tau$ CRS, unweighted
thresholds and static corruptions. Among post-quantum lattice STE works~\cite{afshar2026silent,goyal2026distributed,champion2026silent,xuan2026listen},
Xuan et al.'s \emph{LiSTEn}~\cite{xuan2026listen} addresses the Shamir Lagrange-denominator bottleneck over
$\mathbb{Z}_q$ via binary-lifted programmable secret sharing—bounding integer clearing and adjugate reconstruction
factors to $O(\min\{t \log N \log(t\log N),\, (N-t)\log N\})$ bits and achieving asymptotic ciphertext sizes
$O(\tau_{\max}^{11+\theta})$ under decomposed LWE and $O(\tau_{\max}^{3+\theta})$ under $\ell$-succinct LWE—at the
cost of subexponential modulus-to-noise ratios $2^{O(n^\phi)}$, static challenge-phase security and no concrete
byte sizes. Trusted-setup lattice threshold KEMs~\cite{lapiha2025lattice,boudgoust2026indcca} do not have silent setup.
Hall-Andersen, Simkin and Wagner~\cite{hallandersen2025silent} give concrete post-quantum sizes ($\approx 431$\kB{} overhead for
a 1\MB{} payload at $< n/3$ corruptions) via IK-PKE and optional isogeny NIKE over a 500-slot sampled virtual
committee, trading exact thresholds for a soft $(c \pm \varepsilon)n$ gap (40-bit statistical security), one-shot
adaptive corruption, and per-ciphertext partial decryptions. Construction~A retains exact monotone formulas, unmodified
FIPS~203 ML-KEM and full post-ciphertext adaptive corruption at $168 + 1{,}120\,n$ bytes, while Construction~S reaches
\textbf{2.61\kB{}} (ramp) and \textbf{3.54\kB{}} (adaptive-ROM) public ciphertexts at $n = 128$ under concrete 25--27-bit moduli
by sharing over $\GF(2^{16})$ outside LWE, slicing 2-bit wraps or reconciling per-member seeds, and proving exact
ternary key bounds via Ligero~\cite{ames2017ligero,ben2020proximity}.

\para{Selective opening and QROM.} Result~\ref{res:late} is receiver selective opening, which standard IND-CPA security
does not imply~\cite{bellare2011standard} and which follows in the ROM from non-committing wrap
pads~\cite{hazay2015selective,yang2020possibility}. In the QROM, Pan and Zeng~\cite{pan2023selective} obtain a bound
scaling as $(n_{\mathrm{op}} + 1)^2 q \sqrt{\Adv^{\mathrm{ow}}}$; combining tight adaptive
reprogramming~\cite{grilo2021tight} at challenge generation with windowed semi-classical
O2H~\cite{ambainis2019semiclassical} directly to $\mathrm{K\text{-}PKE}$ IND-CPA yields~\eqref{eq:qrom}, removing all
factors in the number of openings. Adaptive compromise of symmetric primitives is studied
in~\cite{jaeger2020handling}.

\para{Encrypted mempools, reveal optionality and equivocation.} Omitted-transaction leakage under epoch keys is
formalized by Choudhuri et al.~\cite{choudhuri2024mempool}; pairing-based batched threshold schemes
(including silent-setup BEAST-MEV~\cite{bormet2025beast}), shared-trapdoor lattice batch IBE~\cite{boneh2025threshold},
and deployed designs~\cite{bebel2022ferveo,fernando2025trx,fairblock2026fairyring} are surveyed
in~\cite{passeratpalmbach2026sok}. Polynomial cover-free key selection for single-holder key-insulated and
bounded-collusion IBE goes back to Dodis et al.~\cite{dodis2002key}; running the Reed--Solomon codeword across the
committee (\texttt{CodeIndex}, Proposition~1) replaces cover-freeness by threshold erasure, closing same-slot twin-block
equivocation with one key per member. On post-ordering manipulation, Naraghi~\cite{naraghi2026reveal} separates
exogenous from endogenous reveal optionality, proves option migration to $n - t + 1$ blocking coalitions, and introduces
Blind Simultaneous Release using short hash-chain time-locks and MEV-sized slashing stake $S$, while Buterin, Dao and
Drake's \emph{leanSeal}~\cite{buterin2026leanseal} replaces the committee by 30\,s parallel-to-serial SHA-256 puzzles
and malformed-puzzle bonds. Proposition~2 derives the complementary $t \le n - 2f$ ceiling for interactive
possession-voted private delivery, and Construction~S / code-indexed Construction~A eliminate endogenous blocking
options at $t = n - f$ with zero time-locks and zero stake.

\para{Companion papers.} The complementary construction shares one ML-KEM key per event among the validators,
which gives a ciphertext of 1,088 bytes and needs a key-generation
protocol~\cite{arlynx2026when,arlynx2026keygen}. A lattice threshold identity-based scheme has one master key
for every block and an interactive protocol per identity~\cite{arlynx2026master}. Committed key schedules suit
sender-chosen policies, tickets, and committees that must not interact.

\para{Novelty.} \emph{Known:} share-and-encrypt and its static security, sender-chosen thresholds and
policies over independent keys, release of one secret per period, a key pair per period for forward security,
punctured trees, and the one-time signature. \emph{New in this setting, as far as we know:} a committed key
schedule of standard post-quantum KEM keys per consensus outcome, released by seed, with evidence, instances
and erasure; consistency of decryption against a malicious sender, by a check that is itself standard; tickets
as an answer to pending transaction privacy; and a bound for share-and-encrypt against corruption chosen
adaptively after the ciphertext, in both the classical ROM and (via direct $\mathrm{K\text{-}PKE}$ O2H) the QROM.
\emph{New:} the machine-checked Isabelle/CryptHOL proofs; Reed--Solomon code-indexed schedules closing same-slot
twin-block equivocation under stock ML-KEM and collision resistance; the $t \le n - 2f$ reveal-optionality bound for
possession-voted private delivery; and Construction~S with zero-slack Ligero key proofs, 3-ternary masks, reconciled
10-byte wraps for adaptive opening, prepaid one-keyset-per-slot \texttt{Void} disputes and a succinct proof in their
place for large committees, with its algebra machine-checked in Lean~4.
Among published papers and preprints other than the companion papers, we know of no earlier machine-checked
security proof of a threshold encryption or threshold decryption scheme, with or without joint setup. The nearest machine-checked work is on
other threshold primitives: EasyCrypt proofs for stake-based threshold multisignatures under adaptive
corruption~\cite{wuyunsiqin2026every}, and for secret sharing and proactive multiparty
computation~\cite{eldefrawy2019high}.

\section{Limitations}\label{sec:limits}

\para{Key distribution.} No member sends a message to another member. Senders still need the keys, and some
party must serve them: a member, a mirror, or a data-availability layer. A ticketed tag has a public table of
4.85\MB{} per member (303\kB{} per slot under $\GF(2^8)$ \texttt{CodeIndex}), while Construction~S posts 1.02\MB{} of
committee column pairs per active batch at $n = 128$ (reduced to 348.0\kB{} on validators via $(z_i, z'_i)$
recomputation and 0\,B on empty slots, still fetched in full by senders and builders).

\para{Authenticity of commitments.} A root supplied by an untrusted party proves nothing about who controls it.
In Construction~A a member may commit to a copy of another member's key (rejected if both appear in one policy); in
Construction~S the Ligero registration proof binds the member's index and epoch into the Fiat--Shamir statement so
copied pairs are rejected at admission.

\para{Erasure.} Every claim about events that did not occur is about members that erased. The wiping of tree
nodes is tested for memory that is returned to the allocator. Nothing is established about copies on the stack,
on disk, in backups or in swap.

\para{Release timing and collusion.} The library releases only against a decision, but what makes a
block decided is determined by the caller. Evidence does not date a release. And $t$ members that pool their
secrets can decrypt everything encrypted to them as it is broadcast, without detection, as in any
threshold scheme.

\para{Scope of the secrecy proofs.} The Isabelle/CryptHOL theorems (\isa{Consensus\_Release\_A}) formalize committed
schedules in the classical random-oracle model over an abstract KEM; under post-ciphertext corruption the mechanized
statements cover fixed policies, fixed-shape policy families, and chosen tickets (while arbitrary post-key policies and
the QROM reduction~\eqref{eq:qrom} to $\mathrm{K\text{-}PKE}$ IND-CPA are proved on paper). In Construction~S,
Result~\ref{res:srpw} mechanizes the algebraic invariants and adaptive secret-swap bijection in Lean~4, while the
Ligero registration proof, Lemma~CSR, the spectral bound behind the 10-byte wrap and the soundness of the succinct
\texttt{Void} proof are proved on paper, and the 125.3, 119.1 and 113.6-bit post-release sibling figures at rank~5
(159.1, 151.8 and 145.1 bits at rank~6) are primal Core-SVP lattice estimates.
Encryption secrecy reduces via centered subgaussian replenishment (Lemma~CSR) for static release schedules in the 4-byte
ramp mode, and in the random-oracle model for adaptive opening in the 10-byte mode through $t - 8$ shares (or $t - 1$
shares in the 48-byte wrap mode, 8,240\,B at $n = 128$). Removing the $\binom{n}{|O|}$ reduction loss for 4-byte ramp
wraps under adaptive opening, and proving a QROM selective-opening bound for Construction~S, remain open problems.

\para{Keys that decapsulate before release.} A member's key in Section~\ref{sec:scheme} never decapsulates before its
seed is public, and needs IND-CPA security. Keys for summed release, pads, private delivery and recipient mode
decapsulate adversarial ciphertexts and need IND-CCA security (whose QROM reduction~\cite{bindel2019tighter} carries an
explicit injectivity term for derandomized $\mathrm{K\text{-}PKE}$, Appendix~\ref{app:qrom}). Summed release and
recipient mode have machine-checked classical statements; pads and private delivery are prototype extensions.

\para{Mempool gas and succinct disputes.} Private delivery's half-slot point-to-point fan-out is evaluated in local
benchmarks, and the mempool prototype abstracts fork choice to the decision source of Section~\ref{sec:scheme}. In
Construction~S, pre-reserving one keyset's calldata gas (2.21\,M gas at $n = 128$, 8.78\,M at $n = 512$) reserves
capacity for one 55.2--219.6\kB{} keyset on slots where a paid ticket fails re-encryption. The non-zero-knowledge
succinct proof replaces that keyset profitably for large committees and few voided tickets (532--589\kB{} vs.\ 877\kB{}
at $n = 2{,}048$ for one ticket, proved in 7.8--9.4\,s multi-threaded and verified in 0.90--1.3\,s; below the
$n \approx 1{,}000$ crossover, $B_2$ attaches the raw keyset instead) for validators holding the pair directory.

\para{Acknowledgments.} We thank the anonymous Hexagon referee for careful and constructive feedback on
decapsulation-failure bounds, ramp privacy thresholds, and verification boundaries, which materially improved this
paper.

\para{Reproducibility and disclosure.} The companion archive contains the Rust library and the mempool prototype
with their tests, mutation runners, measurement programs and saved outputs, the scripts for the arithmetic in the
text, the Isabelle theories with their session file, the two Lean~4 modules of Result~\ref{res:srpw} as source, the
Python reference vectors, and the reports and audits that this paper draws on. Under the IACR Policy on the Use of Artificial Intelligence Tools, this article is designated \textbf{Predominantly AI-generated work}: AI systems (Anthropic Claude, Google Gemini and OpenAI Codex) performed the bulk of the technical derivations, mechanized Isabelle/CryptHOL theories, Rust implementations, internal audits and drafting under Ember Arlynx's problem formulation, architectural direction and critique. Ember Arlynx takes full responsibility for the work's content and integrity.

{\footnotesize
\bibliographystyle{abbrvunsrt}
\bibliography{refs}
}

\appendix
\section{Full statements}\label{app:statements}

Every statement below is machine-checked in Isabelle/CryptHOL. Under each statement are its theory and the
names of its theorems in the development. An advantage is always that of a reduction or distinguisher that
the development defines explicitly. ``The tree's terms'' for a path are those of Result~\ref{res:tree}: one
advantage against the length-doubling generator per bit and one against the seed expansion. Every locale of
assumptions has an interpretation, with trivial functions and the field $\GF(3329)$, establishing joint consistency of
the locale premises.

\subsection*{Sharing, consistency, evidence}

\begin{stm}[sharing along a formula]\label{stm:sharing}
For a well-formed formula and a set of atoms that satisfies it, reconstruction from the shares at the leaves of
those atoms returns the secret, for every secret and every choice of coefficients. For a set that does not
satisfy it, the distribution of the shares at its leaves, over uniform coefficients ($k - 1$ for a gate that
needs $k$ children), is the same for any two secrets.
\src{Formula\_Sharing}{\isa{recon\_dist}, \isa{share\_private}}
\end{stm}

\begin{stm}[consistency of two decryptions]\label{stm:agree}
Let the formula of a policy be well formed, and let two lists of releases each regenerate the policy's keys for
a satisfying set. If no leaf fails for either list on the key $K$ that the other reconstructs from a given
ciphertext, then both decryptions of that ciphertext, under one context, are equal: the same plaintext or the
same error.
\src{Construction\_A}{\isa{agreement\_core}}
\end{stm}

\begin{stm}[the consistency game]
The adversary outputs a ciphertext and two decryptors, each a policy with keys of its choice, a context and a
list of releases. It wins if both hold enough admitted releases, neither refuses the header, and their results
differ: two plaintexts, a plaintext and an error, or two errors. The probability that it wins is at most the
advantage of an explicit finder of a collision in the map from policy and context to header, plus the
probability that an explicit reduction outputs a seed, a key $K$, a header digest and a leaf at which
decapsulation under the seed's key fails on the encapsulation made with the coins derived from $K$.
\src{Construction\_A}{\isa{agreement}}
\end{stm}

\begin{stm}[the game's ciphertext is the scheme's]
The ciphertext of the secrecy games, with coefficients, coins and body key taken from the hashes of $K$ and
$h$, is the wire form of the output of the encryption function of Statement~\ref{stm:agree}. If a list of
releases regenerates the keys of a satisfying set, no leaf fails for it at $K$, and the body encryption is
correct, the decryption procedure of Statement~\ref{stm:agree} returns the message.
\src{Scheme}{\isa{enc\_with\_is\_seal}, \isa{challenge\_opens}}
\end{stm}

\begin{stm}[a failing leaf in the random-oracle model]\label{stm:failingleaf}
Consider a KEM parameterized by a key-pair distribution $\mathit{keygen}$, a key-and-coins distribution
$\mathit{hgen}$, an encapsulation-hash input map $\mathit{pt}$, encryption $\mathit{enc}$, decryption
$\mathit{dec}$ and implicit-rejection function $\mathit{rej}$, where querying a fresh seed $d$ to the first
lazily sampled oracle draws $(pk, sk) \leftarrow \mathit{keygen}$ and querying a fresh point $\mathit{pt}(pk, m)$
to the second draws $(k, r) \leftarrow \mathit{hgen}$. For any predicate $\mathit{good}$ on key pairs such that
$\Pr_{(pk,sk)\leftarrow\mathit{keygen}}[\neg\,\mathit{good}(pk, sk)] \le \varepsilon$ and, for every point $x$,
$\Pr_{(k,r)\leftarrow\mathit{hgen}}[\exists pk\;sk\;m.\; \mathit{pt}(pk, m) = x \land \mathit{good}(pk, sk) \land
\mathit{dec}(sk, \mathit{enc}(pk, m, r)) \ne m] \le \delta$, an adversary making at most $q_K$ queries to the
first oracle and $q_G$ to the second outputs $(d, m)$ whose decapsulation under $d$'s key pair differs from its
encapsulated key with probability at most $\varepsilon\,(q_K + 1) + \delta\,(q_G + 2)$. For fixed functions
$\mathit{OK}$ and $\mathit{OG}$, evaluating the leaf check equals \isa{kem.fails} of the induced deterministic KEM.
\src{Agreement\_ROM}{\isa{failing\_leaf\_bound}, \isa{leaf\_check\_is\_fails}, \isa{fl\_trivial}}
\end{stm}

\begin{stm}[evidence against an honest member]
Let a member's tags be distinct and its commitment honestly built from seeds. If evidence is valid against that
commitment, then either the list of values that the verifier hashed and the list that the member hashed contain
two different values with the same hash, or the evidence is an equivocation whose two releases contain the
member's own seeds for two conflicting tags.
\src{Evidence}{\isa{evidence\_sound}}
\end{stm}

\begin{stm}[the framing game]
The adversary sees the seed hash and the key of each of a member's tags, chooses a set of tags to be released,
receives their seeds, and outputs evidence. It wins if no two chosen tags conflict and the evidence is valid. It
wins with probability at most the advantage of an explicit collision finder against $H$ plus, for each tag, the
advantage of an explicit inverter that is given $(H(\sigma), ek)$ for a fresh seed and must output $\sigma$.
With the seeds taken from the member's tree, the tree's terms for the shape of that tree are added.
\src{Evidence, Framing\_GGM}{\isa{framing\_bound}, \isa{ggm\_framing\_bound}}
\end{stm}

\subsection*{Static secrecy}

\begin{stm}[the punctured tree]
Result~\ref{res:tree}, for any shape of subtree below the prefix and any distinguisher.
\src{GGM}{\isa{puncture\_forward\_secure}}
\end{stm}

\begin{stm}[static secrecy]\label{stm:rom}
Let the opened set, with the atoms whose keys the adversary registers, be fixed and not satisfy the formula. The
first stage receives every public key and the seeds of the opened atoms and outputs its keys, a context and two
messages. The second receives the ciphertext. Both query a random oracle that maps a point $(K', h')$ to all
coefficients, all coins and the body key for that point. Let the second stage always terminate and the two
stages together query at most $q_D$ points. The advantage is at most
\[ \sum_{l}\,\sum_{b}\,\sum_{D} \bigl(\Adv^{\mathrm{cpa}}_{l,b,D} + \Adv^{\mathrm{mask}}_{l,b,D}\bigr)
   + \Adv^{\mathrm{body}} + \frac{2 q_D}{|\mathcal{K}|}, \]
with $l$ over the leaves, $b$ over the challenge bit and $D$ over the two events of Result~\ref{res:static}. The
terms of a leaf whose atom is opened are zero. $\mathcal{K}$ is the space of message keys.
\src{Secrecy\_ROM}{\isa{rom\_secrecy}}
\end{stm}

\begin{stm}[static secrecy with seeds from the trees]
Statement~\ref{stm:rom} with the seeds of the policy's atoms taken from the members' trees, for an adversary
that is also given every node beside the paths to those atoms. The bound gains, for each challenge bit, the
tree's terms for those paths.
\src{Secrecy\_GGM}{\isa{ggm\_secrecy}}
\end{stm}

\begin{stm}[static secrecy with the seed hashes]
The two statements above in the game where a seed is a pair whose second component $z$ is uniform over a finite
set $Z$, the encapsulation key is a function of the first component, every public key is shown with the value
of a uniformly random function on its seed, and both stages query that function, at no more than $q_H$ points.
With both stages terminating, $a$ the length of the model's list of atoms, which contains every
atom at a leaf and may list each once, and $a'$ the number of distinct unopened atoms, the bound gains
$2\,a'(a + q_H)/|Z|$. The IND-CPA advantages are against the KEM whose public key is the encapsulation key
alone.
\src{Leaf\_Hiding, Leaf\_Hiding\_GGM}{\isa{leaf\_secrecy}, \isa{leaf\_ggm\_secrecy}}
\end{stm}

\begin{stm}[an outcome that was not decided]\label{stm:branch}
Fix an instance, an outcome of it that is decided and another that is not. The policy's honest atoms are the
members' tags for the second. The first stage is given, for every honest member, the node of the decided tag
and the nodes that the member keeps after puncturing the instance. The advantage is at most the bound of
\isa{ggm\_secrecy} for the policy of the outcome that was not decided.
\src{Tickets}{\isa{branch\_secrecy}}
\end{stm}

\subsection*{Corruption after the ciphertext}

\begin{stm}[corruption after the ciphertext, abstract key material]\label{stm:adaptive}
The game of Result~\ref{res:late} without the seed hashes, for abstract key material: a key state, the seed of
each atom as a function of it, opening queries that each cover a set of atoms and return a function of the key
state, and for each atom a \emph{punctured view} from which everything but that atom's seed can be computed.
The bound is~\eqref{eq:late} in this form: the term of a leaf is two IND-CPA advantages, $2 q_P \delta$ for
$\delta$ a bound on the probability of any single KEM secret, and two advantages in distinguishing the atom's
punctured view and seed from an ideal view and a fresh seed. To these are added $2 q_D / |\mathcal{K}|$ and one
advantage against the body. Before the challenge the first stage queries both oracles and may open only inside
the fixed set.
\src{Secrecy\_Adaptive}{\isa{adaptive\_secrecy}}
\end{stm}

\begin{stm}[corruption after the ciphertext, seeds from the trees]\label{stm:adaptiveggm}
The interpretation with one tree per member, seeds at the nodes of the atoms' paths, and opening queries for a
seed or for a single node. A node covers every atom of its tree whose path is not separated from the node's.
The two advantages against the punctured view become the tree's terms for the atom's path. The bound
is~\eqref{eq:late}.
\src{Secrecy\_Adaptive\_GGM}{\isa{adaptive\_secrecy\_ggm}}
\end{stm}

\begin{stm}[keys that carry a function of the seed]
The same for the KEM whose public key is the pair of the encapsulation key and any fixed function of the seed.
Each IND-CPA advantage against that KEM is at most one against the KEM without the function, for an adversary
that draws the function's value itself, plus two advantages in distinguishing the function's value on a fresh
seed from an independent value, given the encapsulation key. The two hiding advantages are left as terms: four
per leaf.
\src{Secrecy\_Adaptive\_GGM, Tickets}{\isa{adaptive\_secrecy\_labelled}, \isa{labelled\_cpa}}
\end{stm}

\begin{stm}[the seed hash as a random oracle]\label{stm:adaptivehash}
Statements~\ref{stm:adaptive} and~\ref{stm:adaptiveggm} in the game where a seed is a pair whose second
component $z$ is uniform over a finite set $Z$, the encapsulation key is a function of the first component,
every public key is shown with the value of a uniformly random function on its seed, and both stages query that
function beside the other two oracles, at no more than $q_H$ points. An opening returns the seeds of the atoms
that it covers. With both stages terminating and $a$ the length of the list of atoms, as in the
static case, the advantage is at most the bound of
Statement~\ref{stm:adaptive} for the KEM whose public key is the encapsulation key alone, plus, for each atom
that is not opened from the start and each challenge bit, $(a + q_H)/|Z|$ and one advantage against that atom's
punctured view. With seeds from the trees the latter is the tree's terms for the atom's path. This is
Result~\ref{res:late}.
\src{Secrecy\_Adaptive\_Hash, Secrecy\_Adaptive\_Hash\_GGM}{\isa{adaptive\_hash\_hop},
\isa{adaptive\_hash\_secrecy}, \isa{adaptive\_hash\_secrecy\_ggm}}
\end{stm}

\begin{stm}[a policy chosen after the keys, from a family]\label{stm:policy}
In the game of Statement~\ref{stm:adaptivehash} for abstract key material, let the first stage, after it has
seen the keys with their seed hashes and has queried the oracles, choose the policy together with the context
and the messages, from a family of $N$ formulas over the atoms. The formulas have one shape: the same gates and
leaf positions, with any atom at any leaf. None of them is satisfied by the initial opened set. Under the
premises of Statement~\ref{stm:adaptivehash}, the advantage is at most the sum, over the $N$ formulas, of that
statement's bound for the formula. The term of a formula is for the adversary that continues when the chosen formula is that one and stops otherwise; no
policy is guessed (a per-(key, position) bound independent of $N$ is analyzed on paper in
Section~\ref{sec:codeindex}).
\src{Secrecy\_Adaptive\_Hash\_Policy}{\isa{hp\_split}, \isa{policy\_secrecy}}
\end{stm}

\begin{stm}[several ciphertexts]\label{stm:multi}
In the game of Statement~\ref{stm:adaptivehash}, for abstract key material and for seeds from the trees, let the
adversary obtain $k$ challenge ciphertexts to one policy, one after another. For each it chooses a context, its own
keys and two messages after it has seen the earlier ciphertexts, and all $k$ encrypt the first message or all the
second. It queries the three oracles throughout. Until the last challenge an opening is answered only if it covers
atoms of the initially opened set alone; afterwards the opening oracle refuses only what would satisfy the formula.
With every stage terminating, the advantage is at most the sum of $k$ bounds of Statement~\ref{stm:adaptivehash},
each for an explicit adversary that encrypts the other challenges itself through its oracles, with query counts in
which the adversary's queries between two challenges, one point of the oracle on $(K, h)$ and one pad point per leaf
are counted $k - 1$ times. An opening outside the initial set between two challenges is not covered.
\src{Secrecy\_Adaptive\_Multi, Secrecy\_Adaptive\_Hash\_Multi}{\isa{multi\_secrecy}, \isa{multi\_hash\_secrecy},
\isa{multi\_hash\_secrecy\_ggm}}
\end{stm}

\begin{stm}[two lemmas of the proof for corruption after the ciphertext]
In the world of the IND-CPA game where the challenge key is independent of the encapsulation, the reduction for
a leaf outputs 1 with probability at most $q_P \delta$: a uniform KEM secret occurs in a pad query with that
probability. And the ciphertext of the game is that of Statement~\ref{stm:rom} with the pad added to the share.
\src{Secrecy\_Adaptive}{\isa{cpa\_redA\_random}, \isa{act\_is\_enc\_with}}
\end{stm}

\subsection*{Tickets}

\begin{stm}[a cover reaches the listed tickets only]\label{stm:cover}
For a set $S$ of tickets in a space of $2^d$ and a ticket $j < 2^d$: some node of the cover of $S$ is a prefix
of the $d$ bits of $j$ if and only if $j \in S$.
\src{Tickets}{\isa{cover\_exact}}
\end{stm}

\begin{stm}[a ticket fixed in advance]\label{stm:ticketstatic}
For a ticket fixed before the keys, and an adversary whose first stage holds what the reduction of
Result~\ref{res:ticket} computes for it, the advantage is at most the bound of \isa{ggm\_secrecy} for that
ticket's policy and the KEM whose public key carries the seed-leaf hash as a fixed function of the seed. And
for a list fixed in advance, the nodes that a member keeps after the decision, its release and the seeds of all
excluded tickets are a special case of Result~\ref{res:tree}: the excluded seeds are indistinguishable from
fresh ones given the rest.
\src{Tickets}{\isa{ticket\_static\_secrecy}, \isa{resolved\_forward\_secure}}
\end{stm}

\begin{stm}[a ticket that the adversary chooses]\label{stm:ticketadaptive}
The adversary chooses the ticket after it has seen every table, and the outcome and the list after the
ciphertext. With the two later stages terminating and at most $q_D$ oracle points in all, the advantage is at
most the sum over the $M$ tickets of the bound of \isa{ticket\_static\_secrecy}.
\src{Tickets\_Adaptive}{\isa{ticket\_adaptive\_secrecy}}
\end{stm}

\begin{stm}[several ciphertexts to tickets]\label{stm:ticketmulti}
For $k$ challenge ciphertexts to tickets of one tag, chosen one after another under one policy over the
members, and one decision whose list includes none of them, the advantage is at most the sum of $k$ advantages
in the single-challenge game, hence of $k$ bounds of the previous statement, each with $k - 1$ oracle points
added to the adversary's own: one for every challenge that the reduction encrypts itself.
\src{Tickets\_Multi}{\isa{multi\_hybrid}, \isa{ticket\_multi\_secrecy}}
\end{stm}

\begin{stm}[tickets with the seed-leaf hash as a random oracle]
Statements~\ref{stm:ticketstatic}, \ref{stm:ticketadaptive} and~\ref{stm:ticketmulti} in the game where the
seed leaf of a ticket is the value of a uniformly random function on the ticket's index and the seed, and every
stage queries that function, at no more than $q_H$ points in all. Every stage terminates, and the header
depends on no key other than those of the committee's members. For a ticket $j$ fixed in advance the bound is
that of \isa{rom\_secrecy} for the policy of ticket $j$ and the KEM whose public key is the encapsulation key
alone, plus the tree's terms for each challenge bit, plus
$2\,m\,(m + c + m\,2^d + q_H)/|Z|$ for $m$ honest and $c$ corrupted members and $2^d$ tickets. For a ticket that
the adversary chooses it is the sum of these bounds over the tickets, and for $k$ ciphertexts it is $k$ such
sums, each with $k - 1$ more points of each oracle. This is Result~\ref{res:ticket}.
\src{Hash\_Inline, Tickets\_Hash}{\isa{hticket\_static}, \isa{hticket\_adaptive\_secrecy}, \isa{hmulti\_hybrid},
\isa{hticket\_multi\_secrecy}}
\end{stm}

\begin{stm}[a policy per ticket ciphertext]\label{stm:ticketpolicy}
In the game of the preceding statement, let the adversary choose with each of $k$ challenges a ticket, a context, two
messages and one policy from a fixed list of $P$ policies over the committee's members, of any shapes. A point of the
oracle that yields coefficients, coins and body key then consists of the policy's shape with $(K, h)$. With every
stage terminating, the advantage is at most the sum, over the $k$ challenges, the $P$ policies and the $M$ tickets,
of the bound for one ticket and one policy, with the reduction's own oracle points added to the query counts. A
bound that does not grow with $P$ is not proved, and neither is a policy whose leaves span several tickets or tags.
\src{Tickets\_Policy}{\isa{pmulti\_hybrid}, \isa{psplit}, \isa{ticket\_policy\_secrecy}}
\end{stm}

\begin{stm}[a ticket under corruption after the ciphertext]\label{stm:ticketlate}
Fix one ticket of one tag before the keys, with the policy of that ticket and the seed leaves hashed by a
random oracle. Statement~\ref{stm:adaptivehash} with seeds from the trees holds for it, in the game in which
the adversary corrupts members adaptively by asking for nodes of their trees. The master secret of a member that
has not punctured the instance opens exactly that member's atom, and is returned as long as the members
corrupted so far, with this one, do not satisfy the policy. What a member holds after it has punctured the
instance, the node of every other ticket, and the release for any list that omits the ticket open no atom, and
are returned at any time, also before the ciphertext.
\src{Tickets\_Late}{\isa{ticket\_late\_secrecy}, \isa{cov\_master}, \isa{cov\_other\_ticket},
\isa{cov\_release}, \isa{cov\_lane}, \isa{cov\_outcome}, \isa{kept\_state}}
\end{stm}

\begin{stm}[a chosen ticket under corruption after the ciphertext]\label{stm:ticketlatenamed}
The key material holds every ticket of the tag, and the seed leaves are hashed by a random oracle. The first stage
sees the encapsulation key and the seed leaf of every ticket of every honest member, queries the oracles, may ask
for tree nodes that cover no key, and chooses the ticket with the context and the messages. The challenge is
encrypted to that ticket's policy. The second stage asks for any node of any honest member's tree, and a node is
refused only if the members whose key for the chosen ticket it covers, with those corrupted so far, satisfy the
policy. With both stages terminating, the advantage is at most the sum, over the $M$ tickets, of the bound of
Statement~\ref{stm:adaptivehash} with seeds from the trees for that ticket's policy, in which the terms for the seed
hash are summed over the honest keys of all $M$ tickets and not of the one ticket.
\src{Tickets\_Late\_Named}{\isa{ticket\_late\_named\_secrecy}, \isa{refusal\_members}}
\end{stm}

\subsection*{Summed release (Appendix~\ref{app:sum})}

\begin{stm}[the view depends on the sum only]\label{stm:sumview}
For any field, any $n$ and $t$, any set $C$ of fewer than $t$ members and any two lists of vectors of equal
length with the same sum: the masked vectors, the sums of all members and the shares of the members in $C$,
with all orders honestly generated, have the same distribution for both lists.
\src{Linear\_Release}{\isa{view\_depends\_only\_on\_sum}}
\end{stm}

\begin{stm}[two batches; an altered share]\label{stm:twobatch}
If $t$ members sum a batch and $t$ members sum the same batch without one order, the two interpolated totals
differ by exactly the mask of that order. And if one member's masked share in one order of a batch is replaced,
the batch rule gives the same verdict, the same honest orders count as contained, and that member's sum changes
by the difference of the two masked shares.
\src{Route\_M\_Code}{\isa{two\_batches\_open\_one\_mask}, \isa{altered\_share\_is\_a\_known\_shift}}
\end{stm}

\begin{stm}[summed release]\label{stm:sum}
Fix a set $C$ of fewer than $t$ corrupted members before key generation. Each honest member has a master
secret, and its KEM key and its signature key for the tag come from the node at the tag's path. The adversary
receives every node beside that path in each honest member's tree and the honest members' encapsulation and
verification keys. It chooses the corrupted members' keys and, for each of $N$ honest orders, two vectors. It
receives the orders encrypted for one of the two families, each expanded from one dealer seed, and outputs any
batch: honest orders verbatim, altered or dropped, and orders of its own. If the batch rule accepts, it
receives every honest member's signed sum. Its advantage counts only if the two families agree in their sum
over the honest orders that the batch contains. An honest order counts as contained if its header, masked
vector and KEM ciphertexts are in the batch, whatever happened to its masked shares. With $E = N(n - |C|)$
honest encapsulations and $L = N(N-1)(n - |C|)$, the advantage is at most $2E$ times the probability that an
honest encapsulation fails to decapsulate, plus $2L$ times the probability that two honest encapsulations to
one key coincide, plus, for each challenge bit,
\begin{itemize}
\item one single-key advantage per honest encapsulation, in the game with one real-or-random challenge followed
  by one list of decapsulation queries asked together;
\item one advantage against the pad as a pseudorandom function, with two queries under each of $E$ independent
  KEM secrets;
\item one collision of the order digest;
\item the tree's terms for each honest member's path;
\item one advantage against the dealer's expansion under $N$ independent seeds.
\end{itemize}
Nothing is assumed about the adversary or about the signature scheme.
\src{Route\_M\_Code}{\isa{route\_m\_seeded\_ind\_cca}}
\end{stm}

\begin{stm}[several tags in order]\label{stm:sumtags}
For $T$ tags played one after another, with the adversary seeing all keys at the start and carrying its state
from tag to tag, the advantage is at most the sum of $T$ single-tag advantages of explicit reductions. Here the
keys of different tags are independent and the sharing is uniform. This statement and the previous one are not
composed.
\src{Route\_M\_Tags}{\isa{route\_m\_tags}}
\end{stm}

\begin{stm}[several tags, interleaved]\label{stm:suminterleave}
The adversary makes two kinds of query, in any order and each for a tag of its choice. One asks for honest
orders of a tag to be encrypted: the adversary chooses the header parts, the two families of vectors and the
corrupted members' keys. The other fixes the batch of a tag: the adversary receives every honest member's sum,
or nothing if the batch rule refuses the batch. The orders of a tag are encrypted once and its batch is fixed
once, afterwards. One hidden bit selects the family in every tag. The advantage is at most the bound of
Statement~\ref{stm:sumtags}, with no premise on the adversary. The keys of different tags are independent, and
the corrupted set is fixed before the keys and is the same for every tag.
\src{Route\_M\_Interleave}{\isa{route\_m\_interleaved}, \isa{route\_m\_interleaved\_ind\_cca}}
\end{stm}

\begin{stm}[summed release, corruption up to the batch]\label{stm:sumlate}
The adversary corrupts members one at a time, while it sees the keys and while it sees the encrypted orders,
until it fixes the batch. A corruption returns the member's seed. A member corrupted in this way does not
release, and the corrupted members remain fewer than $t$. The advantage is at most the sum, over the sets of
fewer than $t$ members that contain those corrupted from the start, of the bound for the game with that set
corrupted before key generation. With no member corrupted at the start there are 5 such sets at $n = 4$ and
$t = 2$, 99 at $n = 7$ and $t = 5$, and 7,099 at $n = 13$ and $t = 9$. In this statement the keys are fresh and
independent, the sharing is uniform, and the pad is a pseudorandom function of the KEM secret. It is not
composed with Statement~\ref{stm:sum}.
\src{Route\_M\_Late}{\isa{late\_split}, \isa{late\_secure}, \isa{late\_ind\_cca}}
\end{stm}

\begin{stm}[the same with the pad as a random oracle]\label{stm:sumlatero}
The game of Statement~\ref{stm:sumlate} in three stages, with the pad of a member in an order the value of a random
oracle on the member's KEM secret and the order digest, which every stage queries. The first stage sees the keys and
chooses the honest orders, the second sees the encrypted orders and fixes the batch, and the third sees the sums.
The first two corrupt members one at a time, fewer than $t$ in all, and receive each one's seed; a corrupted member
does not release. Let the stages terminate and make at most $q_1$, $q_2$ and $q_3$ pad queries, and let a batch have
at most $q_b$ orders. With $E$ and $L$ as in Statement~\ref{stm:sum}, for the members not corrupted at the start, the
advantage is at most $2E$ times the probability that an honest encapsulation fails to decapsulate, plus $2L$ times
the probability that two honest encapsulations to one key coincide, plus two collision advantages against the order
digest, plus for each of the $E$ honest encapsulations and each challenge bit one single-key advantage in the game of
Statement~\ref{stm:sum}, plus $2E\,(q_1 + q_2 + q_3 + q_b + N)\,\delta$ for $\delta$ a bound on the probability of
any single KEM secret. No term grows with the number of admissible corrupted sets, and there is none for the pad.
The keys are fresh and independent and the sharing is uniform. A corruption after the batch is fixed is not covered,
and the statement is not composed with Statement~\ref{stm:sum}.
\src{Route\_M\_Late\_RO, Route\_M\_Late\_RO\_Bad, Route\_M\_Late\_RO\_Key}{\isa{lro\_secure\_hterm}, \isa{lro\_secure}}
\end{stm}

\subsection*{Recipients and mixers (Appendices~\ref{app:modes} and~\ref{app:tickets})}

\begin{stm}[release to a recipient]\label{stm:recipient}
The adversary sees the recipient's public key and may ask, before and after the challenge, for the recipient's
full decryption of any message key, header digest, associated data, recipient ciphertext and body, except the
challenge itself. After it has seen the challenge's recipient ciphertext it chooses the message key $K$, the
associated data and two messages. Its advantage is at most twice the probability that a fresh encapsulation to
a fresh key fails to decapsulate, plus, for each challenge bit, one IND-CCA advantage against the KEM and one
advantage against the derivation of the body key as a pseudorandom function of the recipient's KEM secret, plus
one one-time IND-CCA advantage against the body. There is one challenge per recipient key.
\src{Recipient\_CCA}{\isa{recipient\_cca\_secrecy}}
\end{stm}

\begin{stm}[several ciphertexts to one recipient key]\label{stm:recipientmulti}
For $k$ challenge ciphertexts to one recipient key, made in rounds, with one hidden bit for all rounds and a
decryption oracle that is available throughout and refuses every challenge made so far, the advantage is at
most the sum of $k$ single-challenge advantages of explicit adversaries, hence $k$ times the bound of
Statement~\ref{stm:recipient}.
\src{Recipient\_Multi}{\isa{recipient\_multi}, \isa{recipient\_multi\_cca}}
\end{stm}

\begin{stm}[one honest mixer]\label{stm:mixer}
Two honest items contain two payloads in one order or the other. The adversary sees both items, chooses the
batch that an honest mixer decrypts, and sees everything that the mixer outputs. A batch that contains exactly
one of the two items ends the game. The advantage is at most four times the failure probability above plus two
advantages in the game of Statement~\ref{stm:recipient}. With each layer's coins expanded from the buyer's 32
bytes, as in the code, four advantages against that expansion are added. This is one honest mixer and two
honest items.
\src{Mixer\_CCA, Cascade\_Layer}{\isa{mixer\_unlinkable}, \isa{cascade\_layer\_unlinkable}}
\end{stm}

\begin{stm}[a cascade with one honest mixer]\label{stm:cascade}
A cascade is a list of mixers with one honest mixer at any position. The adversary chooses the keys of all
other mixers after it has seen the honest mixer's key, and plays them: it receives every hidden value as the
buyers post it, chooses the batch that the honest mixer is given, and sees what the honest mixer outputs. It
chooses the commitments of the honest buyers and a sequence of swaps of two buyers. Either buyer $i$ hides the
$i$-th commitment, or the buyers hide the commitments after the swaps have been applied. A batch that contains
some but not all of the honest buyers' items as they reach the honest mixer ends the game. The advantage is at
most the sum, over the swaps, of the bound of Statement~\ref{stm:mixer} for one layer. Any reassignment of the
commitments of $N$ buyers is a sequence of at most $N - 1$ swaps.
\src{Cascade\_Whole}{\isa{cascade\_unlinkable}, \isa{cascade\_unlinkable\_layer}}
\end{stm}

\section{Secondary material}\label{app:secondary}

Each part states whether its content is proved, argued, measured or arithmetic. Sizes are exact byte lengths of encoded
messages produced by the implementation. Library timings in Appendices~\ref{app:sum}, \ref{app:tickets}
and~\ref{app:eval} run single-threaded on an isolated Zen~5 core pinned at 4.0\,GHz (medians of $\ge 10$ samples in
Table~\ref{tab:a} and summed release); Table~\ref{tab:thresholds} reports medians of 82 paired runs on AMD EPYC-Milan;
and prototype mempool and succinct-proof timings in Appendix~\ref{app:mempool} are single-run local measurements
excluding network and consensus transport.

\subsection{Summed release}\label{app:sum}

In a batch auction a committee should reveal the sum of the encrypted orders and no single order. This is a
second mode of release from the same key schedules: the members publish a function of what they decapsulate,
and never a seed.

\para{Construction.} A trader with a vector $x$ over $\GF(p)$, $p = 2^{32} - 5$, publishes $y = x + r$ and
shares the mask $r$ among the members at threshold $t$, with one encrypted share each. The instance of the tag
is decided with a \emph{batch} of orders as its outcome. Each member decapsulates its encrypted shares of that
batch in private, adds its shares, releases only the sum, and punctures the key. Any $t$ correct sums give the
sum of the masks and hence of the vectors, and Berlekamp--Welch decoding corrects up to $(m - t)/2$ wrong sums
among $m$.

\para{Formal statements.} The masked vectors, all sums and the shares of fewer than $t$ members depend on the
orders only through their sum, for every field and size (Statement~\ref{stm:sumview}). Against an adversary that
chooses the batch, the signed sums of the honest members reveal the honest vectors only through their sum over
the honest orders in the batch (Statement~\ref{stm:sum}). For several tags this holds when they are played one
after another (Statement~\ref{stm:sumtags}) and when their orders and batches interleave
(Statement~\ref{stm:suminterleave}), in both cases for independent keys per tag. Against members that are
corrupted between key generation and the batch, a bound holds that is a sum over the admissible corrupted sets
(Statement~\ref{stm:sumlate}), and, with the pad as a random oracle, a bound without that sum
(Statement~\ref{stm:sumlatero}).

\para{Requirement on the KEM.} Here the members' committed keys decapsulate ciphertexts that others chose,
and the members publish a function of the result. The mode needs IND-CCA security of the KEM for those keys,
where seed release needs IND-CPA. For the reason given in Section~\ref{sec:late}, the leaf of such a key
contains no hash of its seed. It contains the hash of a one-time signature key.

\para{Four rules and the attacks that motivate them.} The mode has four rules. Without the first or the second
a single order is disclosed, and without the third the same disclosure is left to the caller. We report the
attacks because each rule is one that a design of this kind needs, and because the second and third attacks
were found by stating the mode as a game.

\emph{Pads are keyed to the order.} As first built, every pad was keyed to a digest shared by all orders of a
policy, and a batch refused only a byte-identical repeat. An outsider copied an honest order's encrypted shares
under a masked vector $y'$ of its own. Every member then removed the pad from the honest share twice, and a
batch of the two decoded to $2x + y' - y$, which gives $x$. Now each pad is keyed to a digest of the order's
header, masked vector and KEM ciphertexts, and a batch in which one KEM ciphertext is addressed to one member
twice is refused before anyone decapsulates.

\emph{Pads are added in the field.} The masked shares are outside the order digest, since a pad cannot key
itself, so a copy of an honest order with one masked share altered passes the batch rule in place of the
original. When the pad was an exclusive-or into the bytes of the share, a member whose masked share had every
bit flipped summed $4 - s$ in place of $s$. Its sum then missed the polynomial through the other members' sums
by $4 - 2s$, which gives $s$. With $t - 1$ corrupted members, or with $t$ members flipped and $n \ge 2t$, the
order was disclosed alone, and a test recovered one at $n = 4$, $t = 2$. The proof went through for a pad added
in the field and failed for the pad as built. Now an encrypted share contains $s + v \bmod p$, with $v$ drawn by
rejection from $X$ over the member's KEM secret, the order digest and the member's position. An altered word
changes that member's sum by the difference, which the builder knows and could have added with an order of its
own (Statement~\ref{stm:twobatch}). The batch check also refuses any word at or above $p$, so removing a pad
cannot fail and whether a member releases depends on the batch's bytes alone.

\emph{One batch per instance.} The library first took the batch from its caller. Puncturing limits a member to
one sum. It does not give all members the same batch. If $t$ members sum a batch and $t$ others sum it without
one order, both totals decode, and their difference is that order's mask (Statement~\ref{stm:twobatch}).
Corrupted members count on both sides, so the attack works whenever $n - |C| \ge 2(t - |C|)$ for a corrupted set
$C$, and a test runs it with real keys at $n = 4$, $t = 2$. So the batch is the outcome of the instance. The
block that lists a tag's orders fixes their batch digest, before the instance's deadline and at most once, and
the instance's decision contains the digest once that block is committed locally. A member sums the batch with
that digest, and refuses any other before it decapsulates anything, which leaves it able to sum the right one.
That all honest members then sum one batch is the agreement of the chain on the committed block, and it is the
premise of Statement~\ref{stm:sum}.

\emph{Sums are signed.} The release contains a signature of the committed one-time key over the batch digest
and the sum. Two differing signed sums of one member are evidence against it, and so is one signed sum for a
batch that the instance did not fix. The combiner refuses an unsigned sum.

\para{Trust boundary and mechanized scope.} Because summed release verifies signatures rather than Shamir degree or
input range, a sender or builder can shift up to $(m - t)/2$ members' sums (corrected by Berlekamp--Welch decoding, e.g.\ up to two
shifted sums at $t = 3, m = 7$) or spoil decoding above that bound, and range/funding checks or Sybil-batch padding
belong to the host application. As in any threshold aggregation protocol, $t$ colluding members that retain unpunctured
keys can evaluate a second batch off-chain. Statements~\ref{stm:sumview}--\ref{stm:sumlatero} mechanize view
invariance, static and interleaved multi-tag secrecy, and corruption between key generation and batch fixation;
corruption after batch fixation before release, tree-derived key composition in the late-corruption summed games, and
WOTS+C unforgeability remain outside those theories.

\para{Cost} (measured). With 256 values per order and a batch of 100 orders, an order is 34.9\kB{} at
$n = 16$ and 212\kB{} at $n = 100$. A member's release is a sum of 1,024 bytes and a signature of 608. A
member's sum took 15 and 53\,ms and combining 35 and 221\,ms; a signature check is 3,060 hash calls, and combining
makes one per sum.

\subsection{Release to a recipient, and one payload per outcome}\label{app:modes}

\para{Release to a recipient.} The header contains one more ML-KEM ciphertext $c_R$, to a recipient's key with
fresh coins, and the body key becomes $X(K \cat \mathit{ss}_R \cat h)$. The policy layer stays publicly
verifiable: anyone verifies the releases and the re-encryption of every encrypted share. Only the recipient can
decrypt the body, even when every member has released. The coins of $c_R$ cannot come from $K$, since $K$
becomes public. The ciphertext does not identify the recipient, and a sender who encrypts to another key passes
the public check. The mode adds 1,088 bytes: 113,288 bytes at $n = 100$. The recipient's key is long-lived and
decapsulates whatever is sent to it, and Statement~\ref{stm:recipient} is for that attack, with the adversary
choosing $K$, which covers a party that holds every member's seed. For $k$ ciphertexts to one recipient key the
bound is $k$ times that of one (Statement~\ref{stm:recipientmulti}). A recipient that holds no satisfying set
of releases is not covered by Statement~\ref{stm:recipient}, and no argument that its key then adds nothing is
written out. Nothing is claimed about hiding who the recipient is.

\para{Encryption per outcome.} A sender encrypts one payload per outcome of an instance. Each payload is framed
with a flag and a length and padded to the longest, and a missing outcome is a dummy of the same length. After
the decision one payload can be decrypted. The others remain confidential against members that erased
(Statement~\ref{stm:branch}, for two outcomes fixed in advance).

\subsection{Shared encapsulation randomness}\label{app:shared}

The natural compact scheme has one matrix per slot, member keys $t_i = A s_i + e_i$, one shared ciphertext part
$u = A^{\!\top} r + e_1$ and a part $v_i = t_i^{\top} r + e_{2,i} + \lceil q/2 \rfloor m_i$ per member, with the
parameters of ML-KEM-768. Its ciphertext would be about $1{,}126 + 128\,n$ bytes. Both attacks were run on a
numerical model of it (measured).

\para{Rogue keys.} A member registers the public vector $(333, 0, 0)$. Its own part $v_i$ then encodes the first
polynomial of $r$ with candidates spaced 333 apart against noise of about $\pm 106$, and decoding recovers it
exactly. Three such members recovered $r$ and decrypted the shares of all five honest recipients.

\para{Honest keys, revealed secret keys.} A member whose secret key is known yields a noisy linear equation
over the integers in the shared randomness. Least squares over such members recovered 537 of the 768
coefficients of $r$ from 64 members, 765 from 512, and all 768 from 1,024, after which the share of every other
member decrypted.

Proofs of well-formed keys would stop the first attack and not the second (argued). Noise large enough to hide
the signal does not fit under the modulus 3329. mmCipher batches lattice encryption of different messages to
different keys near the optimal rate, with its own parameters and for well-formed
keys~\cite{wang2025mmcipher}.

\subsection{Tickets}\label{app:tickets}

\begin{table}[t]
\caption{Ticket release per member, 4,096 tickets, one tag in the key schedule (measured). Minimum, mean and
maximum over 1,000 random draws. A prefix with $k$ holes is the first $1{,}024 + k$ tickets with $k$ of them
omitted at random.}\label{tab:cover}
\centering\footnotesize\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lrr@{}}
\toprule
Listed tickets & Nodes & Bytes \\
\midrule
prefix of 1,024 & 1 & 192 \\
prefix, 1 hole & 1 / 11 / 11 & 192 / 881 / 882 \\
prefix, 8 holes & 36 / 51 / 57 & 1,903 / 2,479 / 2,712 \\
prefix, 32 holes & 115 / 137 / 153 & 5,466 / 6,346 / 6,968 \\
random 256 & 236 / 248 / 255 & 33,862 / 36,024 / 37,681 \\
random 1,024 & 866 / 892 / 927 & 79,877 / 82,483 / 85,590 \\
random 2,048 & 1,420 / 1,471 / 1,511 & 98,266 / 101,555 / 104,337 \\
all 4,096 & 1 & 128 \\
\bottomrule
\end{tabular}
\end{table}

\para{Release sizes} (measured). Table~\ref{tab:cover}. For the same 1,024 tickets a random set costs 430 times
the bytes of a prefix: 82\kB{} per member, 8.2\MB{} over 100 members. Releasing 1,024 random tickets took
8\,ms per member and verifying the release 2\,ms. That no cover node reaches an unlisted ticket was also run
for all 65,535 non-empty subsets of a 16-ticket space.

\para{Other costs} (measured). A member generates $M$ keys per ticketed tag, 74\,ms for 4,096. A
sender fetches the $n$ keys of its ticket with their paths, 1,655 bytes each. The ciphertext grows by 5 bytes.
Encrypting 32 bytes to 100 members' ticket keys took 1.6\,ms and decrypting with 67 releases 3.8\,ms.

\para{Admission keys.} A submission signed with ML-DSA-65 would add 5,339 bytes. The one-time key is
WOTS+C~\cite{hulsing2022sphincsc} with 24 hash chains of 24-byte values and $w = 256$, a salt that the signer
searches for until the 24 digest digits sum to 3,060, and no checksum chains: among digit vectors with one sum,
the only one that is at least a given vector everywhere is that vector. The holder is a hash of the public seed
and the chain ends, and a verifier rebuilds it, so no public key is transmitted. A signature is 608 bytes. By
our estimate (argued), inverting a chain costs about $2^{192}$ hash calls classically and finding a second salt
and message with the same digits about $2^{182}$, each halved in the exponent by Grover search; the tight
argument is that of~\cite{hulsing2022sphincsc} and was not redone for these parameters. The cost moves to
validators: checking a submission is 3,060 hash calls, about 2\,ms, so a block of 1,024 submissions costs each
validator about two seconds of one core (measured). With $w = 16$ a signature would be 1,184 bytes and checking
about an eighth of that (arithmetic).

\para{Grant certificates.} One grant certificate covers all requests of a block. Each acknowledger signs once,
over the Merkle root of the block's grants, their number and a height before the cutoff, and signs a block's
list whole or not at all. A certificate for $R$ reservations with $a$ signatures is $14 + 110R + 3{,}311a$
bytes: 168.9\kB{} for 51 signatures, and 110 bytes per reservation. The chain records a certificate whole and
refuses it whole if one of its grants is not on record. On a chain view that honoured a second certificate for
a ticket, the first holder's excluded order can be decrypted; a test shows that harm as well as the evidence.

\para{Key rows.} A sender needs the keys of one ticket from all members: 165.5\kB{} at $n = 100$ with one path
per member. A \emph{row} commits to all members' key hashes for one ticket, one tree holds the rows, and the
sender needs one path: 118.8\kB, of which 118.4 are the keys. Both ways of checking give the same policy
digest. The registry derives the row commitment from the members' own commitments. A wrong row commitment would
give an attacker a member's share in every ciphertext encrypted with it, so the check is public: deriving needs
131\kB{} of key hashes per member and no key, and a row commitment that is not the derived one is refuted by one
entry against the member's own path, 1,142 bytes. Deriving a row commitment from the columns of 100 members
took 0.5 seconds.

\para{An interface for sender anonymity.} The reservation, the ticket in the header and the admission key are
public. Hiding the sender needs admission keys that cannot be linked to their buyer, a way for reservations and
submissions to be sent without an address, and a private fetch of one row. Only the first is built, up to an
interface. Accounts buy one-time keys in public, each under a hiding value, and a \emph{mint} publishes the list
of key commitments in ascending order; a listed key signs a spend that specifies a tag and the submission's
holder. The mint has two implementations. A stub holds a one-time pad per key and knows every link; with it,
for four keys bought by three accounts, the whole public view is byte for byte the same under all 24 assignments
of keys to purchases (measured). The second is a cascade of mixers, each of which removes one ML-KEM layer from
the whole batch, sorts, and erases its key. One honest mixer hides which of two honest items contains which key
(Statement~\ref{stm:mixer}), and one honest mixer at any position of the cascade hides the assignment of the
commitments of $N$ honest buyers, at $N - 1$ times the bound for one layer (Statement~\ref{stm:cascade}). The
cascade is not robust: any mixer can stop it, and a buyer whose item is dropped from a batch must discard the
list. A robust mint is a shuffle of the list among the committee, which a companion paper
treats~\cite{arlynx2026shuffle}; it is not connected to this library. A list of 4,096 keys was minted through
the cascade in 0.3 seconds. Whatever the mint, the network address that a spend, a request or a submission
arrives from, the party that serves a row, and the number of keys that an account bought stay linkable.

\subsection{The mempool}\label{app:mempool}

\para{Member cost} (arithmetic from the measured time to commit one ticketed tag, 74\,ms for 4,096 keys with both
trees). One key per ticket per slot is about 38 seconds of one core for a period of 8,192 slots with 256 tickets
each. The full key table would be 2.5\,GB per member per period; a member can regenerate one slot's table in about
5\,ms and need not store it.

\para{Same-slot twin-block countermeasures} (Proposition~1 proved on paper; alternatives built and tested in the
prototype). Table~\ref{tab:codeindex} compares Reed--Solomon \texttt{CodeIndex}~\eqref{eq:codeindex} against
independent per-member hashing $y_i = H'(i, s, \mathit{id}) \bmod L$ under pair search and adaptive corruption
(Proposition~1(ii)). At $n = 128, f = 42, t = 86$, independent hashing with $L = 32$ offers only 54 bits of adaptive
pair-search work ($2^{70}$ static), and reaching 128 bits requires $L = 512$ keys per slot with zero offline margin
($L = 4{,}096$ with 12 offline). Under \texttt{CodeIndex} over $\GF(2^8)$ ($L = 256$, $303$\kB{} table per member per
slot, $k = 32$), cross-block agreement is deterministically at most $k - 1 = 31$, closing twin-block equivocation under
256-bit collision resistance for every $t \ge 74$ (up to 12 offline honest members at $n = 128$, 54 at $n = 256$, and
143 at $n = 512$ over $\GF(2^9), k = 29$). Three alternative defenses in the prototype trade non-interactivity or
blindness instead:
\begin{itemize}
\item \emph{A refusal rule.} A member that observes two signed headers for slot $s$ refuses the slot permanently and
  erases its instance at once; effective only when at least $n - t + 1$ members see both blocks before releasing.
\item \emph{Keys per ticket, fetched at ticket creation.} Each member answers the sender before $B_0$ with a 4,671-byte
  signed key derived from the ticket hash, adding one pre-block round of interaction.
\item \emph{A pad per ciphertext, or private key delivery} (Section~\ref{sec:private}), both requiring IND-CCA keys and
  member processing per transaction.
\end{itemize}

\begin{table}[t]
\caption{Reed--Solomon \texttt{CodeIndex} vs.\ independent per-member hashing against adaptive pair search
(Proposition~1, arithmetic). Table size per member per slot is $1{,}184\,L$ bytes ($303$\kB{} at $L = 256$).}\label{tab:codeindex}
\centering\footnotesize\setlength{\tabcolsep}{2.3pt}
\begin{tabular}{@{}rrrll@{}}
\toprule
$n, f$ & $t$ & Off. & Hash $L$ & \texttt{CodeIndex} \\
 & & & (128 / 80\,b) & ($\GF(2^m), k$; valid $t$) \\
\midrule
128, 42 & 86 & 0 & 512 / 128 & $\GF(2^8), 32$; $t{\ge}74$ \\
128, 42 & 74 & 12 & 4,096 / 512 & $\GF(2^8), 32$; $t{\ge}74$ \\
256, 85 & 171 & 0 & 64 / 32 & $\GF(2^8), 32$; $t{\ge}117$ \\
512, 170 & 342 & 0 & 32 / 16 & $\GF(2^9), 29$; $t{\ge}199$ \\
2,000, 666 & 1,334 & 0 & 8 / 8 & $\GF(2^{11}), 24$; $t{\ge}690$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[t]
\caption{Private key delivery at option-free thresholds $t = f + 1$, $t_h = 2f + 1$ ($f = \lfloor(n-1)/3\rfloor$,
Proposition~2; sizes and single-thread times measured on a 32-byte payload, which are invariant in $t$). Setting
$t = \lfloor 2n/3\rfloor + 1$ instead creates a $w \le f$ reveal/block option.}\label{tab:private}
\centering\footnotesize\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
$n$ & $t$ & $t_h$ & Public & Delivery & Encrypt & Check \\
 & & & bytes & bytes & ms & ms \\
\midrule
128 & 43 & 85 & 4,257 & 2,105 & 2.7 & 0.3 \\
256 & 86 & 171 & 8,353 & 2,137 & 5.5 & 0.8 \\
512 & 171 & 341 & 16,545 & 2,169 & 12 & 2.3 \\
2,048 & 683 & 1,365 & 65,697 & 2,233 & 63 & 25 \\
\bottomrule
\end{tabular}
\end{table}

\para{Sizes and times of private key delivery.} Table~\ref{tab:private}. The public header is 81 bytes: a label
$H(\text{hash of } B_0 \cat j \cat \text{ticket})$, $t$, $n$ and the root. The ticket's one-time key signs the
header and, separately, the rest. A member stores a key only after six checks: the delivery specifies its
position; the block is known and has that ticket, and the header's label, $t$ and $n$ are right; the ticket's
holder signed the header; no key is held for this context yet; the instance still exists; and the decapsulated
key hashes to the leaf that the path and the signed root identify. Seventeen failing cases in the test leave no
state behind. Processing a delivery took about 2\,ms. A sender's deliveries are 269\kB{} in all at $n = 128$.

\para{Attributing a failed decryption.} If decryption fails, the decryptor asks for paths. A key whose path
does not lead to the header's root is skipped and its signature is evidence, so exactly $t$ good keys decrypt
against $n - t$ members that sign wrong keys. And $t$ keys with valid paths that do not decrypt the ciphertext
prove to every validator that the sender encrypted wrongly; the ticket is then not executed and no member is
blamed.

\para{Bandwidth per slot} (arithmetic from measured message sizes). With 64 encrypted transactions at
$n = 128$, of the 1.43\MB{} that every validator receives, encrypted transactions are 0.31\MB. The rest is the
members' two signed messages per slot, possession statements and responses, and 0.85\MB{} of that is ML-DSA-65
signatures. In a protocol in which every member casts a consensus vote in every slot, a member could put a Merkle
root of its statements into the vote that it signs anyway; the 0.85\MB{} would become 8\kB{} and the total
0.60\MB{} per slot, not counting the votes. Ethereum's present consensus is not such a protocol: a validator is
assigned to one committee and attests once per epoch of 32 slots~\cite{ethereum2026specs}, so a member's two
statements of consecutive slots cannot both be carried by its own attestations. For Ethereum as specified the
figure is the one with two aggregated certificates per slot, 0.81\MB.
The deliveries, 17\MB{} per slot in total, each cross the network once to one member.

\para{Open questions for private delivery.} A mechanized security statement for possession-voted private delivery
(combining IND-CCA ML-KEM transport with the public delivery-match bit and adaptive key release), per-member p2p
rate-limiting against invalid deliveries under valid headers, and duplicate-ciphertext tie-breaking per ticket remain
open; Construction~S in Section~\ref{sec:srpw} avoids all three by broadcasting short public ciphertexts without
possession voting.

\para{Construction~S parameters, directory-free verification and prepaid \texttt{Void} settlement} (wire sizes exact
from the prototype at rank $K = 5$, sum-of-3-ternaries mask, $d_u = 13$). Table~\ref{tab:srpw} reports exact wire lengths
across $n \in \{128, 512, 2{,}048\}$ at threshold $t = \lfloor 2n/3 \rfloor + 1$. In ramp mode a ciphertext header consists of
the compressed shared vector $c_1 \in R_q^5$ ($2{,}080$\,B at 13 bits/coefficient, keeping wrap failure below $2^{-157}$
per coefficient even for an extremal admitted key with $\|z\|_\infty = 4$) followed by $4n$ bytes of sliced wraps. In
adaptive-ROM mode $c_1$ takes 14 bits per coefficient ($2{,}240$\,B) and is followed by $10n$ bytes of wraps, 8 of
reconciliation hints and 2 of masked share per member; an extremal admitted key then fails a wrap with probability
below $2^{-248}$ at each of the three moduli (18.63 standard deviations), and reconciliation is exact up to an error of
$\lfloor (q - 7)/16 \rfloor$, which is $2{,}096{,}895$ at $q = 33{,}550{,}337$. Both modes add the 16-byte AEAD tag. The
prototype keeps a wider ROM wrap of 48 bytes per member, which transports a chosen seed with a share that hides the key
from $t - 1$ members, at 8,240, 26,672 and 100,400\,B for the three committee sizes. Each member's released vector
$z_i \in [-4, 4]^{1280}$ occupies 640\,B in 4-bit nibble packing (642\,B on wire with a 2-byte member index). In
directory-free mode, validators store only $32n$ bytes of epoch roots (4.1\kB{} at $n = 128$), skip empty slots at zero
byte and pair cost, and verify active slots from $t$ authenticated $(z_i, z'_i)$ releases ($1{,}826$\,B each) plus
$n - t$ Merkle-opened silent columns ($4{,}546$\,B each at $n = 128$). When one or more seen tickets fail
re-encryption, $B_2$ marks them \texttt{Void} and attaches a single keyset of $2 + 642\,t$ bytes (55,214\,B = 2.21\,M
calldata gas at 40\,gas/byte, 3.7\% of a 60\,M gas block at $n = 128$), charged equally against the prepaid
reservations of the voided tickets while every \texttt{Opened} ticket receives a full refund.

\begin{table}[t]
\caption{Construction~S wire sizes at rank $K = 5$ with the sum-of-3-ternaries mask (an estimated 125.3, 119.1 and
113.6 Core-SVP bits after one release at the three moduli, $d_u = 13$ in ramp mode and 14 in ROM mode, 16-byte AEAD tag
included in CT overhead; ROM is the 10-byte wrap). Dir.-free witness is paid only on active slots;
\texttt{Void} keyset is paid at most once per slot (gas at 40\,gas/B).}\label{tab:srpw}
\centering\footnotesize\setlength{\tabcolsep}{2.5pt}
\begin{tabular}{@{}rrrrrrrr@{}}
\toprule
$n$ & $t$ & $q$ & Ramp & ROM & Dir.-free & \multicolumn{2}{c}{\texttt{Void} keyset} \\
 & & bits & CT (B) & CT (B) & witness & bytes & gas \\
\midrule
128 & 86 & 25 & 2,608 & 3,536 & 348.0\kB{} & 55,214 & 2.21\,M \\
512 & 342 & 26 & 4,144 & 7,376 & 1.42\MB{} & 219,566 & 8.78\,M \\
2,048 & 1,366 & 27 & 10,288 & 22,736 & 5.81\MB{} & 876,974 & 35.1\,M \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[t]
\caption{Construction~S at $n = 128, f = 42$ under reconstruction thresholds $t = 2f + 1 = 85$ and
$t = n - f = \lfloor 2n/3 \rfloor + 1 = 86$ (measured on AMD EPYC-Milan, release build, medians of 82 paired runs across two
admitted rank-5 rosters). ``Hidden'' is the maximum number of shares from which the key remains hidden ($t - 16$ in
ramp mode, $t - 8$ in 10-byte ROM mode; a twin-block proposer holds at most $f + 28 = 70$).}\label{tab:thresholds}
\centering\footnotesize\setlength{\tabcolsep}{2.8pt}
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
Mode & $t$ & Hidden & CT (B) & \texttt{Void} (B) & Enc ms & Comb ms & Dec ms \\
\midrule
Ramp & 85 & 69 & 2,608 & 54,572 & 5.25 & 6.92 & 6.32 \\
Ramp & 86 & 70 & 2,608 & 55,214 & 5.20 & 7.02 & 6.32 \\
ROM & 85 & 77 & 3,536 & 54,572 & 9.29 & 6.90 & 13.03 \\
ROM & 86 & 78 & 3,536 & 55,214 & 9.33 & 6.94 & 13.00 \\
\bottomrule
\end{tabular}
\end{table}

\para{The succinct proof for voided tickets} (measured prototype sizes and timings; proof length varies by $\approx 1\%$
with the Fiat--Shamir transcript due to column-collision and Merkle-path deduplication). Table~\ref{tab:succinct} gives the proof of
Section~\ref{sec:srpw} for a block with one opened and one voided ticket. The witness is a matrix of digits in $\{-4, \dots, 4\}$ whose rows are polynomials of
degree below $\ell$: the $2 \cdot 1{,}280$ coefficients of $(z_j, z'_j)$ for each of the $t$ releasing members, and for
each voided ticket the balanced base-9 digits that place every wrap coefficient in its decoding interval (16
coefficients per member in ramp mode, 64 in ROM mode, which is why a voided ROM ticket costs more). A row holds
$\lfloor \ell/t \rfloor$ digits of each member (23, 11 and 5 at the three sizes), so one voided ramp ticket needs 119,
248 and 548 rows. The rows are encoded
at rate $1/32$; the prover commits them, answers a challenge in $\GF(q^6)$ with the quotient of the combined $P_9$
identity by $X^\ell - 1$ in eight pieces and a univariate sumcheck for the linear constraints, commits those ten
polynomials, folds all rows into one polynomial of degree below $\ell$ under a second challenge, and opens 134 columns
of both commitments. With unique-decoding radius $e = \lfloor (32\ell - \ell - 1)/2 \rfloor$ a false statement passes
on at most $33/64$ of the columns, so the column test errs with probability at most $(33/64)^{134} < 2^{-128.05}$, and
each algebraic stage with probability at most $32\ell/q^6 \le 2^{-134}$. The validator checks every \texttt{Opened}
ticket by re-encryption from its tape and tests the candidate tape that the proof names for each \texttt{Void} ticket,
so the proof itself only binds that candidate to the $t$ keys.

\begin{table}[t]
\caption{The succinct proof for one voided ticket, against the keyset it replaces (rate $1/32$, 134 opened columns,
soundness error at most $2^{-128}$ per stage). Verification time is for ramp mode; in ROM mode at $n = 2{,}048$ it is
0.90\,s. Proving at $n = 2{,}048$ takes 7.8\,s and 9.4\,s.}\label{tab:succinct}
\centering\footnotesize\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
$n$ & $t$ & $\ell$ & \multicolumn{2}{c}{Proof (B)} & Keyset & Verify \\
 & & & ramp & ROM & (B) & \\
\midrule
128 & 86 & 2,048 & 183,554 & 190,991 & 55,214 & 28\,ms \\
512 & 342 & 4,096 & 293,595 & 315,830 & 219,566 & 98\,ms \\
2,048 & 1,366 & 8,192 & 532,093 & 589,240 & 876,974 & 1.3\,s \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Measurements of the scheme}\label{app:eval}

\begin{table}[t]
\caption{The scheme of Section~\ref{sec:scheme}, one committee, 32-byte plaintext, threshold
$\lfloor 2n/3 \rfloor + 1$ (measured). The last row is two of three guardians and 67 of 100 validators.}
\label{tab:a}
\centering\small
\begin{tabular}{@{}rrrrr@{}}
\toprule
$n$ & $t$ & Bytes & Encrypt ms & Decrypt ms \\
\midrule
16 & 11 & 18,120 & 0.25 & 0.58 \\
100 & 67 & 112,200 & 1.60 & 3.67 \\
128 & 86 & 143,560 & 2.07 & 4.74 \\
2,000 & 1,334 & 2,240,200 & 52.9 & 128.4 \\
$3 + 100$ & & 115,601 & 1.65 & 3.79 \\
\bottomrule
\end{tabular}
\end{table}

Table~\ref{tab:a} gives ciphertext sizes and times. Decryption costs about twice encryption because it
regenerates the keys of the releasing members and re-encapsulates every encrypted share. Times exclude key
retrieval, the checks of key paths and the creation of releases. A release is 594 bytes in a key schedule of
10,000 tags and 690 in one of 100,000, and verifying one took 4.7 and 5.5 microseconds. Committing to 10,000 tags
took 281\,ms, almost all of it key generation, and 100,000 took 2.8 seconds. Processing the decision of an
instance took 0.4\,ms. After the decisions of 1,000 instances a member's state was 192 nodes, about 12.9\kB.

\subsection{Quantum random-oracle bounds}\label{app:qrom}

\para{Why black-box KEM composition fails in the QROM} (proved on paper). In the classical random-oracle proof of
Result~\ref{res:late}, the reduction leaves each unopened leaf's wrap pad $X(\text{``wrap''} \cat \mathit{ss}_l \cat h
\cat l)$ undefined at challenge time and programs it when the atom opens. Against superposition queries to the disjoint
union $O$ of $H$, $X$ and ML-KEM's 64-byte hash $G(\mathrm{cn}_l \cat H(ek_l)) = (\mathit{ss}_l, r_l)$, lazy
programming fails, and treating ML-KEM as an abstract KEM nests ML-KEM's own QROM key-indistinguishability square root
($4\sqrt{(d+1)(\Adv^{\mathrm{cpa\text{-}kpke}} + 4q\cdot 2^{-256})}$) inside the wrap pad's O2H square root, yielding
an $O(q \cdot (\Adv^{\mathrm{cpa\text{-}kpke}})^{1/4})$ bound that is vacuous at $q = 2^{64}$.

\para{Direct reduction to $\mathrm{K\text{-}PKE}$ via chained reprogramming and windowed O2H.} Opening ML-KEM one layer
to its standard-model inner public-key encryption scheme $\mathrm{K\text{-}PKE}$ places both ML-KEM's hash point
$g_l = \mathrm{cn}_l \cat H(ek_l)$ and the wrap pad point $x_l = (\text{``wrap''}, \mathit{ss}_l, h, l)$ inside a
single semi-classical O2H window and eliminates all factors in the number of openings. Let $O_0$ be the initially
opened set, $L'$ the number of leaves outside $O_0$, $A'$ the number of atoms outside $O_0$, and $q = q_0 + q_1$
($d = d_0 + d_1$) the pre- and post-challenge query counts (and query depths). Four hybrids yield~\eqref{eq:qrom}:
\begin{enumerate}[leftmargin=1.6em]
\item \emph{Seed-hash windows ($H_0 \to H_1$).} For each atom $a \notin O_0$, open a window on $\{\sigma_a\}$ from the
  start of the game until $a$ opens, answering in-window queries with an independent oracle $O'$ and restoring $O$ when
  the window closes (zero cost on closure because both games thereafter answer with $O$). Semi-classical
  O2H~\cite[Theorems~1--2]{ambainis2019semiclassical} plus one GGM tree hop per path (simulated via $2q$-wise
  independent polynomials~\cite[Theorem~6.1]{zhandry2012secure}) and the 256-bit min-entropy of the unused seed half
  $z_a$ bound the shift by $2\sqrt{(d+1)P_{\sigma,b}}$ with
  $P_{\sigma,b} \le 4q A'\, 2^{-256} + \sum_{a \notin O_0} \Adv^{\mathrm{tree}}_{\sigma,a,b}$.
\item \emph{Chained challenge reprogramming ($H_1 \to H_2$).} At challenge formation, the derivation bundle
  $\rho(K, h) = (\mathrm{cf}, \mathrm{cn}, \mathrm{bk})$ has min-entropy 256 bits from $K$; conditioned on fresh
  $\mathrm{cn}_l$, each $g_l$ has 256 bits of min-entropy; and conditioned on fresh $\mathit{ss}_l$, each $x_l$ has 256
  bits of min-entropy. Chaining tight adaptive reprogramming~\cite[Theorem~1]{grilo2021tight} across these $1 + 2L'$
  positions replaces every challenge oracle value by fresh uniform randomness for the challenger and all subsequent
  queries at additive cost $\varepsilon_{\mathrm{rep}} = (1 + 2L')(\sqrt{q_0 \cdot 2^{-256}} + q_0 \cdot 2^{-257})$,
  turning each leaf ciphertext $c_l = \mathrm{K\text{-}PKE.Enc}(ek_l, \mathrm{cn}_l; r_l)$ into a fresh randomized
  encryption of a uniform message.
\item \emph{Post-challenge O2H windows ($H_2 \to H_3$).} From the challenge onward, open a window on $\{(K, h)\}$
  (never closed) and, for each $l \notin O_0$, a window on $\{g_l, x_l\}$ that closes when leaf $l$'s atom opens. By
  semi-classical O2H from the post-challenge state, $|{\Pr[H_2] - \Pr[H_3]}| \le 2\sqrt{(d_1+1)P_{2,b}}$. Inside
  $H_3$, the masked shares of never-opened leaves are independent of their shares, so by secret-sharing privacy on
  every admissible final opened set the view is independent of $K$ and one AEAD hop ($\Adv^{\mathrm{body}}$) removes
  the challenge bit.
\item \emph{Bounding $P_{2,b}$ via $\mathrm{K\text{-}PKE}$ IND-CPA.} Splitting the first semi-classical $\mathrm{Find}$
  event into commuting projectors over $\{(K,h)\}$, $\{x_l\}$ and $\{g_l\}$ gives $4q_1(1 + L')\,2^{-256}$ for
  $\{(K,h)\}$ and $\{x_l\}$ (whose keys $K$ and $\mathit{ss}_l$ are uniform while their windows remain open). For
  $\{g_l\}$, one GGM tree hop ($\Adv^{\mathrm{tree}}_{l,b}$) makes $ek_l$ fresh, after which the two-message
  $\mathrm{K\text{-}PKE}$ IND-CPA distinguisher receiving $(ek_l, m_0, m_1, \mathrm{Enc}(ek_l, m_\beta; r))$ holds
  \emph{both} candidate messages $(m_0, m_1)$ and therefore implements the semi-classical membership test at
  $m_0 \cat H(ek_l)$ coherently without measuring a random query~\cite[\S4.2]{ambainis2019semiclassical}, shifting
  $\mathrm{Find}$ on $\{g_l\}$ to $m_1$ (independent of $c_l$, cost $4q_1\cdot 2^{-256}$, absorbed into
  $4q_1 L'\cdot 2^{-256}$) at cost $\Adv^{\mathrm{cpa\text{-}kpke}}_{l,b}$. Summing over $b \in \{0,1\}$
  gives~\eqref{eq:qrom}.
\end{enumerate}

\para{Recipient mode and IND-CCA decapsulation in the QROM.} Statement~\ref{stm:recipient} uses a long-lived ML-KEM-768
recipient key that decapsulates adversarially chosen ciphertexts. Replacing the classical PRF and IND-CCA steps by
Bindel et al.~\cite[Corollary~1 and Theorem~5]{bindel2019tighter} yields a QROM recipient-mode bound in which the body
key PRF adds $2\sqrt{dq \cdot 2^{-256}}$ and ML-KEM-768 IND-CCA adds
\begin{multline*}
  2\sqrt{(d+2)\bigl(\Adv^{\mathrm{cpa\text{-}kpke}} + 8(q+1)\,2^{-256}\bigr)}
  + 4\sqrt{dq\,2^{-256}} \\
  {} + \bigl((4d+1)\delta + \sqrt{3\varepsilon_{\mathrm{inj}}}\bigr)(q + q_{\mathrm{dec}})
  + 2\varepsilon_{\mathrm{inj}},
\end{multline*}
where $\delta = 2^{-164.8}$ is ML-KEM-768's decapsulation failure bound and $\varepsilon_{\mathrm{inj}}$ is the
probability over $(ek, dk) \leftarrow \mathrm{KeyGen}$ that derandomized $\mathrm{K\text{-}PKE}$ fails to be injective
on messages. Unlike $\delta$, $\varepsilon_{\mathrm{inj}}$ has no published unconditional proof for ML-KEM-768 and
therefore enters recipient-mode QROM security as an explicit hypothesis; the seed-release theorems of
Sections~\ref{sec:scheme}--\ref{sec:tickets} never decapsulate before release and do not depend on
$\varepsilon_{\mathrm{inj}}$.

\subsection{Search for a failing leaf in ML-KEM-768}\label{app:failure}

Statement~\ref{stm:failingleaf} bounds the probability of exhibiting a failing leaf after $q_K$ key-generation hash
queries and $q_G$ encapsulation hash queries by $\varepsilon\,(q_K + 1) + \delta\,(q_G + 2)$ for any key-pair predicate
$\mathit{good}$. To estimate $\varepsilon$ and $\delta$ for ML-KEM-768 ($q = 3{,}329$, $d = 256$, $k = 3$, centered
binomial law $\mathrm{CBD}_2$, compression depths $(d_u, d_v) = (10, 4)$), we adopt the rounding-error independence
heuristic of the standard's failure analysis~\cite{nist2024fips203}: for a fixed key pair $(\mathbf{s}, \mathbf{e})$,
decryption errs on a coefficient iff $|\langle \mathbf{e}, \mathbf{r}\rangle - \langle \mathbf{s}, \mathbf{e}_1 +
\mathbf{c}_u\rangle + e_2 + c_v| \ge 833$, where $\mathbf{c}_u, c_v$ follow the centered rounding laws of
$\mathsf{Compress}_{10}$ and $\mathsf{Compress}_4$ on uniform inputs (exact convolution on an honest key gives
$2^{-165.2}$, against $2^{-164.8}$ in FIPS~203 Table~1). For $\lambda > 0$, let $a_j = \ln M_{\mathrm{CBD}_2}(j\lambda)$
and $g_j = \max_{\pm}\ln M_{\mathrm{CBD}_2 + c_u}(\pm j\lambda)$ for $j \in \{1, 2\}$, and score a key pair by
$S(\mathbf{s}, \mathbf{e}) = \sum_{j\in\{1,2\}} (a_j n_j(\mathbf{e}) + g_j n_j(\mathbf{s}))$, where $n_j(\mathbf{x})$
counts coefficients of absolute value $j$ among the $768$ coordinates. Defining $\mathit{good}$ by $S(\mathbf{s},
\mathbf{e}) \le L$ gives an exact multinomial tail upper bound on $\varepsilon = \Pr[S > L]$ and a two-sided
256-coefficient Chernoff bound $\delta \le 256\,e^{L - 833\lambda}(M_{e_2+c_v}(\lambda) + M_{e_2+c_v}(-\lambda))$
(\nolinkurl{docs/silent-release-checks/failure_search.py}). Because FIPS~203 hashes $m \cat H(ek)$ with SHA3-256 and a
uniform matrix $\hat{A}_\rho \in R_{3329}^{3\times 3}$ admits two distinct $[-2,2]^{1536}$ preimages
$(\mathbf{s}, \mathbf{e})$ of the same $(\rho, \mathbf{t})$ with probability at most
$9^{1536}/3329^{768} < 2^{-4120}$, conjoining unique short representation into $\mathit{good}$ reduces the fiber event
of Statement~\ref{stm:failingleaf} (modulo a SHA3-256 collision across queried keys) to a single key pair per query
point. Table~\ref{tab:failsearch} reports the resulting upper bounds minimized over $(\lambda, L)$.

\begin{table}[ht]
\caption{Estimated upper bounds on $\varepsilon\,(q_K + 1) + \delta\,(q_G + 2)$ for ML-KEM-768 under the rounding-error
independence heuristic (\texttt{failure\_search.py}).}\label{tab:failsearch}
\centering\footnotesize\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
$\log_2 q_K$ & $\log_2 q_G$ & $\lambda$ & $L$ & $\log_2\varepsilon$ & $\log_2\delta$ & $\log_2\text{bound}$ \\
\midrule
0 & 0 & 0.23 & 85.3 & $-117.3$ & $-115.4$ & $-113.6$ \\
0 & 64 & 0.25 & 92.0 & $-65.6$ & $-126.8$ & $-62.4$ \\
40 & 40 & 0.23 & 85.3 & $-117.7$ & $-115.3$ & $-75.1$ \\
64 & 64 & 0.23 & 85.3 & $-117.7$ & $-115.3$ & $-51.1$ \\
80 & 80 & 0.23 & 85.3 & $-117.7$ & $-115.3$ & $-35.1$ \\
96 & 96 & 0.23 & 85.3 & $-117.7$ & $-115.3$ & $-19.1$ \\
\bottomrule
\end{tabular}
\end{table}

\end{document}